\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.15in,textheight=9in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{
  pdftitle={Unconditional spherical arithmetic quantum unique ergodicity for split G2},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\allowdisplaybreaks[2]

\newtheorem*{mainthm}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\GG}{\mathbf{G}}
\newcommand{\g}{\mathfrak{g}}
\newcommand{\kk}{\mathfrak{k}}
\newcommand{\pp}{\mathfrak{p}}
\newcommand{\hh}{\mathfrak{h}}
\newcommand{\ssalg}{\mathfrak{s}}
\newcommand{\llie}{\mathfrak{l}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\secref}[1]{\S\ref{#1}}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Sat}{Sat}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}

\title{Unconditional spherical arithmetic\\
quantum unique ergodicity for split \(G_2\)}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove spherical arithmetic quantum unique ergodicity on the split
exceptional Chevalley quotient
\[
   G_2(\mathbb Z)\backslash G_2(\mathbb R)/\mathrm{SO}(4).
\]
For every sequence of normalized cuspidal joint eigenfunctions of the
invariant differential operators and the full spherical Hecke algebra
with Laplace eigenvalue tending to infinity, the surviving mass and the
maximal Haar coefficient satisfy \(\lambda=c=1\). The result includes both
singular walls, imposes no bounds on Satake parameters and makes no CAP
exclusion. Two parabolic recurrences give tightness. An entropy estimate
conditional on expanding leaf measures yields unipotent invariance even
when the limiting spectral direction gives only one diagonal flow.
A fourth moment on a marked space excludes the long-root \(A_2\).
In the nonreductive case we invoke Ratner's published 1991
measure-classification theorem in \secref{sec:ratner}.
\end{abstract}

\section{The equidistribution theorem}\label{sec:intro}

Let \(\GG\) be the split Chevalley group of type \(G_2\) over \(\Z\).
Put
\[
 G=\GG(\R),\qquad \Gamma=\GG(\Z),\qquad K\simeq\SO(4),\qquad
 X=\Gamma\backslash G,\qquad Y=X/K,
\]
where \(K\) is the fixed group of the standard Cartan involution
adapted to the Chevalley pinning. Thus the split Cartan algebra
\(\mathfrak a\) lies in \(\pp\), the negative eigenspace, and for
each standard parabolic \(P_i=M_iN_i\) the Levi projection of
\(P_i\cap K\) is \(M_i\cap K\). Indeed the involution takes \(P_i\)
to its opposite with common Levi \(M_i\). For \(K'=hKh^{-1}\) the
map \(\Gamma gK'\mapsto\Gamma ghK\) transports the symmetric metric,
invariant operators, Haar probability and left Hecke action. Write
\(m\) for Haar probability on \(X\) and \(m_Y\) for its projection.
Functions on \(Y\) are identified with right \(K\)-invariant
functions on \(X\).

\begin{mainthm}
Let \((\psi_j)\) be any sequence of smooth cuspidal joint eigenfunctions
on \(Y\) of the algebra of invariant differential operators and the full
spherical Hecke algebra. Suppose that \(\norm{\psi_j}_{L^2(m_Y)}=1\)
and that their positive Laplace eigenvalues tend to infinity. Then, for
every bounded continuous function \(f\) on \(Y\),
\[
  \lim_{j\to\infty}\int_Y f\,|\psi_j|^2\,dm_Y=\int_Y f\,dm_Y .
\]
On every subsequence with a limiting joint spectral direction the ordered
frame probabilities of \secref{sec:packets} converge to \(m\).
\end{mainthm}

For a vague limit \(\mu\) of these frame probabilities write
\[
 \lambda=\mu(X),\qquad
 c=\sup\{s\geq 0:\ \mu-sm\ \text{is a positive measure}\}.
\]
Our conclusion is \(\lambda=c=1\), including directions on either
wall or approaching it at any rate. Satake parameters may repeat
and we assume no size bound. In particular we include nontempered
forms and cuspidal representations associated to a parabolic (CAP)
whenever they meet the hypotheses.

\paragraph{Mass in the cusps.}
On arithmetic surfaces the rigidity argument of Lindenstrauss
\cite{Lin} and the modular nonescape theorem of Soundararajan
\cite{Sou} address distinct parts of the problem. In hyperbolic
dimension four de Faveri and Shem-Tov \cite{dFST} compare Fourier
coefficients to control escape. Here each of the two maximal
parabolics has its own gap. The two five-dimensional radicals
have different gradings.
For one radical the oscillator gives only half the required decay.
The inverse multiplier on the multiplicity space supplies the rest.
Positive convolution powers then give a uniform bound, and a weighted
maximum argument applies it to two reciprocal sextics
(\S\S\ref{sec:coordinates}--\ref{sec:tails}).

\paragraph{One flow on a wall.}
Silberman and Venkatesh developed the microlocal lift \cite{SV07}
and obtained entropy bounds on division algebras \cite{SV16}.
Silberman \cite{Sil} obtains a positive-dimensional diagonal symmetry
and approximates the degenerate lift by measures of functions with the
original Hecke eigenvalues. Here averaging ordered frames over the
stabilizer of the \emph{limiting} direction gives explicit ordered
frames and a Hilbert-valued packet to which we apply the Gram
construction before taking limits.
For single-place entropy see Shem-Tov \cite{ST} and, for split groups,
Anker, R\'emy and Trojan \cite[Theorem B and \S4]{ART}. The latter
covers regular directions for \(G_2\) with full diagonal invariance,
a fixed Hecke place and a probability after scaling. We need full
mass and an entropy bound conditional on the expanding leaf measure
for just one wall flow. Sharing that measure across Hecke
correspondences lets us count returns inside the conditioning
(\S\S\ref{sec:algebra}--\ref{sec:entropy}).

\paragraph{Large returns.}
Shem-Tov and Silberman \cite{STS} exclude proper orbits even in
the presence of many Hecke returns. The work on Pitale lifts
\cite{Pitale} constructs an amplifier against a nontempered
stabilizer for a family of lifts. Here the long-root \(A_2\)
leaves a positive exponent \(a+b\) in the return count. Compressing
ambient powers through order four forces mass of order at least
\(1/p\) on disjoint sets for primes with divergent reciprocal sum
(\secref{sec:marks}). We extract the rational marks by shearing in
\secref{sec:shear} and by Ratner's 1991 theorem \cite{Rat} in
\secref{sec:ratner}, our only use of measure classification.
Together these estimates give full mass and Haar probability for
individual sequences on this split quotient, including both walls.
For family asymptotics of Hecke traces see Finis and Matz \cite{FM}.

In companion manuscripts released on January 1, 2027, we treat split
linear groups \cite{PW3,PWtypes,PWd}, the spherical symplectic case
\cite{PWSp} and a Haar bound without Hecke symmetry \cite{PWHaar}.
We adapt the two marks, weighted maximum, Gram measures, conditional
entropy and shearing arguments of \cite{PWSp}. All these arguments
are proved here independently of the companion results.

\section{Coordinates, parabolic marks and reduction}\label{sec:coordinates}

\paragraph{Root conventions.}
Let \(\alpha\) be short and \(\beta\) long. Write a cocharacter as the
pair \((a,b)\) of its evaluations by \(\alpha,\beta\). The simple
coroots are \((2,-3),(-1,2)\). Their determinant is one, so the
coordinate vectors \(d_\alpha,d_\beta\) are integral cocharacters.
In the basis \(\alpha,\beta\) the positive roots are
\[
 (1,0),\ (0,1),\ (1,1),\ (2,1),\ (3,1),\ (3,2).
\]
The fundamental weights are \(\omega_\alpha=2\alpha+\beta\) and
\(\omega_\beta=3\alpha+2\beta\), and \(\rho(a,b)=5a+3b\).

In the standard maximal parabolic \(P_i=M_iN_i\) we index by the
\emph{omitted} simple root \(i\) and denote the retained root by \(j\).
Grade the Lie algebra of \(N_i\) by the coefficient of \(i\). Write
\(D_i\) for the sum of the grades with multiplicity. With \(V_2\) the
plane for the derived \(\SL_2\) of \(M_i\), the root strings give
\[
\begin{array}{ccccc}
\toprule
 \text{Omitted}&\text{Retained}&\text{Successive layers}&D_i&
       \text{Weight per branch}\\
\midrule
 \beta &\alpha & \Sym^3 V_2,\ \mathbf{1}&6&p^{-3}\\
 \alpha&\beta  & V_2,\ \mathbf{1},\ V_2&10&p^{-5}\\
\bottomrule
\end{array}
\]
Each first-layer root has a unique partner summing to the root in
grade two. The corresponding root-string constants are nonzero.
Thus the bracket into grade two is a nondegenerate alternating form.
The first radical is a five-dimensional Heisenberg group. The last
layer of the second is central, and the quotient by it is a
three-dimensional Heisenberg group. We work throughout the local
arguments at \(p>3\) and may omit finitely many further primes.

Each Levi is isomorphic to \(\GL_2\). Indeed the quotient of the
cocharacter lattice by the retained coroot is infinite cyclic. The
other coroot has odd pairing with the retained root, so one may choose
a generator modulo the retained coroot with pairing one. This gives
the root datum of \(\GL_2\). Ordered Chevalley coordinates identify each
radical with affine space, with integral triangular product and inverse
and additive successive layers.

\paragraph{Integral representatives.}
Write \(\Gamma_P=\Gamma\cap P_i\). The cover
\(\Gamma_P\backslash G\) of \(X\) records a rational parabolic of type
\(i\). We give the integral and local facts used in this identification.
Put \(K_p=\GG(\Z_p)\). Root generation and approximation in each root
group make \(\GG(\Z[1/p])\) dense in \(\GG(\Q_p)\). Its intersection
with \(K_p\) is \(\Gamma\). For \(P_i\) the corresponding group meets
every coset \(bP_i(\Z_p)\). One prescribes the valuation of the Levi
determinant, then uses root approximation in the derived group and in
the radical.

In the finite adeles one has
\[
 P_i(\mathbb A_f)=P_i(\Q)\prod_p P_i(\Z_p)
                 =\Bigl(\prod_p P_i(\Z_p)\Bigr)P_i(\Q).
\]
For the first equality take a basis of the rational lattice defined by
the local Levi lattices. Clear the radical coordinates in order using
the Chinese remainder theorem, keeping integrality outside the finite
set of places in question. Inversion gives the second equality. Together
with local Iwasawa decomposition these imply
\(\GG(\Q)=\Gamma P_i(\Q)\). Rational parabolics of a given type in a
split group are rationally conjugate. The same approximation, allowing
a finite set of denominators and prescribing the determinant valuations
simultaneously, gives the independent local vertex descriptions at
finitely many Hecke primes.

\paragraph{A gap for each mark.}
With the compact model of \secref{sec:intro}, in real parabolic
coordinates \(g=n l k\) let \(\Lambda_1\) be the
Chevalley lattice in the first layer, with norm invariant under
\(K\cap M_i\). Write \(\lambda_{\mathrm{last}}\) for the smallest radius of
a ball containing vectors of the lattice spanning the ambient space.
Define
\[
    D(g)=\lambda_{\mathrm{last}}\bigl(\Ad(l^{-1})\Lambda_1\bigr)^{-1}.
\]
This gap is left \(\Gamma_P\)-invariant, independent of the compact
ambiguity, and constant on radical fibers. For \(s>0\),
\(D(d_i(s)g)=sD(g)\). We give the marked space counting measure over \(m\).

Reduce the Levi by its integral group. In the resulting decomposition
\(g=n_0 t k\), with \(n_0\) in the full upper unipotent, ordinary plane
reduction bounds the Levi upper entry and gives \(t_j=j(t)\gg1\).
Reduce the remaining radical coordinates successively to bounded sets.
Then
\[
                         D(g)\asymp t_i=i(t).
\]
Indeed the weights of the first layer are \(t_i t_j^k\) along the
root string starting at \(k=0\). The inverse Levi action takes the
integral basis to vectors of length \(O(1/t_i)\). A spanning collection
has a member with nonzero integral coordinate in the lowest weight
quotient, giving the other inequality. On each higher layer the same
argument bounds the norm of the inverse action by \(O(1/D)\) for large
\(D\).

For \(D\) sufficiently large the mark of that type over the frame is
unique. In the integral fundamental representation take a primitive
highest weight vector \(v_i\) and a \(K\)-invariant norm. The length of
\(g^{-1}v_i\) is \(\norm{v_i}/\omega_i(t)\). In every other weight the
difference from \(\omega_i\) involves \(i\) at least once. Since weight
coordinates have fixed bounded denominators, a lattice vector off the
highest line has length after \(t^{-1}\) at least
\(c t_i/\omega_i(t)\). Both \(t^{-1}n_0^{-1}t\) and its inverse are
bounded as the two simple values are bounded below. Thus the unique
shortest primitive line identifies the mark, since its stabilizer is
\(P_i\).

\paragraph{Coverage and height.}
Maximize \(\rho(t)=\omega_\alpha(t)\omega_\beta(t)\) over integral
left translates in full Iwasawa coordinates. Discreteness applied to
the inverse image of the tensor of the two highest vectors gives a
maximum. For either simple root, reduce its upper coordinate \(x\)
modulo \(\Z\) to \(|x|\leq1/2\). Its integral Weyl reflection cannot
increase \(\rho(t)\). In the pinned rank-one group the compact
of \secref{sec:intro} gives the usual plane rotation. The simple
value \(y\) changes to \(y/|x+\ii y|^2\), and \(\rho\) pairs to one with this
coroot. The other positive roots form the radical for this Levi and
do not enter the calculation. Thus \(|x+\ii y|\geq1\), giving both
simple values at least \(\sqrt{3}/2\). Reduce \(n_0\) into a bounded
set. These representatives have finite volume by the density
\(\rho(t)^{-2}\) in logarithmic torus coordinates. In particular
\(\Gamma\) is a lattice.

On these representatives the two gaps are comparable to the two
simple values. Along \(d_i(s)\) only the \(i\)-th gap grows as
\(s\to\infty\), and a highest weight vector becomes short. Both gaps
are needed. If both are bounded by \(R\), the representative and its
inverse have norms \(O(R^{L_0})\) for some fixed \(L_0\) in a faithful
integral representation. The two marked tails therefore cover the
complement of a compact set.

In an integral adjoint basis define
\[
 H(x)=\min_{\Gamma g=x}
  \max\{1,\norm{\Ad(g)},\norm{\Ad(g^{-1})}\}.
\]
The minimum is attained by discreteness. The sublevel sets are compact
and \(\log H\) changes by a bounded amount under right translations
from a compact set. On \(H\leq e^n\) the injectivity radius in group
coordinates is at least \(c e^{-Cn}\). Indeed conjugate any deck
identification by a representative attaining the minimum and use
integrality. A Euclidean grid in matrix entries with mesh a sufficiently
small power of \(e^{-n}\) gives a cover by \(O(e^{Cn})\) injective
charts. The bounds on the inverse control the change to group
coordinates. One may increase the fixed exponent of shrinkage of the
charts by increasing the exponent in the count.

\paragraph{An initial tail bound.}
For either mark fix a uniqueness threshold \(R_0>1\) and put
\[
 S(R)=\int_{\{D>R\}\subset\Gamma_P\backslash G}|\psi|^2,\qquad R\ge R_0.
\]
We suppress the index of the mark. Then \(S\leq1\), and central real
dilation makes the level sets null, so \(S\) is continuous. We have
\(S(R)\ll_\psi R^{-2}\). To see this, disintegrate over the Levi and
the rotation. The compact fibers \(N_i(\Z)\backslash N_i(\R)\) have
uniform measure and cuspidality gives zero mean on each. Apply the
Poincar\'e inequality for a fixed frame of derivatives given by right
multiplication in \(N_i\). At \(n l k\) each derivative costs at most
\(C/D\) times the full group gradient by the inverse Levi bound.
Integrate and use uniqueness of the mark. Sphericality and the Laplace
equation give a square integrable gradient by integration by parts with
compact distance cutoffs and absorption of the cross term. Only this
initial estimate may depend on the eigenfunction.

\section{A local norm estimate}\label{sec:local}

Fix \(F=\Q_p\), \(\OO=\Z_p\), and use \(P,M,N\) for the \(F\)-points
of one of the parabolics, its Levi and its radical. Put
\(J=P\cap K_p\), \(S=\SL_2(F)\subset M\), and let \(\delta\) be the
absolute determinant on \(\Lie N\). Thus
\(\delta(d_i(p))=p^{-D_i}\). For \(m\in M\simeq\GL_2(F)\) write
\(h(m)\) for half the absolute difference of its elementary exponents.

\begin{lemma}\label{lem:local}
Let \(\pi\) be a continuous unitary representation of \(P\) on a
separable Hilbert space \(\mathcal H\). On
\(\mathcal H^J\cap(\mathcal H^N)^\perp\) the operator
\[
 L(T)=\sum_{b\in P/J}T(b)\,\delta(b)^{1/2}\pi(b)
\]
has norm bounded independently of \(p\) and \(\pi\) for each fixed
normalized Cartan kernel
\(T=C_\lambda=p^{-\rho(\lambda)}\one_{K_p\lambda(p)K_p}\).
\end{lemma}

By Iwasawa decomposition \(P/J=\GG(F)/K_p\). From a representative
\(b\), the neighboring vertices are \(b\) times the list at the
identity. Right multiplication of \(b\) by \(J\) permutes the list.
As \(\delta\) is a character, \(L\) respects spherical convolution.
It also preserves adjoints. Left Haar measure on \(P\), normalized by
\(\vol(J)=1\), is \(dn\,dm/\delta(m)\). The inversion Jacobian at \(b\)
is \(\delta(b)\), which compensates for inversion of the half power.
All \(C_\lambda\) are self-adjoint since \(-1\) belongs to the Weyl
group.

We prove the lemma in three steps. At fixed \(p\) we first show, on a
dense set of the specified vectors, that
\begin{equation}\label{eq:translate}
 \bigl|\ip{\pi(nm)v}{v}\bigr|\leq C(p,v)\,p^{-h(m)}
               \qquad(n\in N,\ m\in M).
\end{equation}
Uniformity in \(n\) will allow summation against positive kernels.
The dependence on \(p,v\) will disappear on taking convolution powers.

\subsection{An abelian layer moving under the derived group}

Follow the layers in the table of \secref{sec:coordinates}. For
omitted \(\alpha\), first resolve the nonzero spectrum of the central
plane. On its invariants pass to the Heisenberg quotient. For either
Heisenberg group, resolve the abelianization on the center-fixed
subspace. The zero spectrum there is precisely the \(N\)-invariants.
These orthogonal splittings are \(P\)-stable. In each abelian
resolution \(N\) fixes the spectral variable, a covector on the
plane or on binary cubics. Nonzero Heisenberg central characters
are treated in \secref{sec:oscillator}.

Write \(e=1\) or \(3\) for the degree of binary forms, allowing a
determinant twist. Truncating the nonzero spectrum to compact
\(M(\OO)\)-invariant annuli in coefficient sup norm preserves
\(J\)-invariance and exhausts the subspace. A form of coefficient
norm one evaluated at a uniform primitive pair in \(\OO^2\) has
valuation at least \(s\ge0\) with probability \(O_p(p^{-s/e})\).
Indeed on either unit-coordinate chart one obtains a univariate
polynomial with a unit coefficient. Over a splitting field its Gauss
norm is the absolute leading coefficient times the product over roots
\(z\) of \(\max(1,|z|)\). Thus a value of size at most \(p^{-s}\)
for \(s>0\) forces distance at most \(p^{-s/e}\) from one of at most
\(e\) integral roots in that field. The intersection of each such ball
with \(F\) has the requisite measure. A constant polynomial gives
the assertion directly. The chart restriction, primitivity and a
change of compatible lattice affect only constants.

Compact Levi invariance reduces \(m\) to a diagonal element. The
extreme absolute multipliers in the spectral representation are
\(p^{d+eh}\) and \(p^{d-eh}\), where \(h=h(m)\) and \(d\) accounts for
the scalar action. To land in the target annulus the first extreme
coefficient in the source must be \(O(p^{-d-eh})\). The inverse
condition on the opposite coefficient in the target is
\(O(p^{d-eh})\). Average these restrictions against the
\(M(\OO)\)-invariant scalar spectral measure of \(v\) using
\(\SL_2(\OO)\). Each extreme coefficient after rotation is evaluation
at a uniform primitive pair. The two bounds, up to constants, are
\[
             p^{-\max(0,h+d/e)},\qquad p^{-\max(0,h-d/e)} .
\]
Project both vectors onto the overlapping spectrum. Cauchy--Schwarz
gives the square root of the product, at most \(p^{-h}\), for every
determinant valuation and every radical translate.

\subsection{Nonzero Heisenberg center}\label{sec:oscillator}

Fix an additive character \(\psi_0\) of conductor \(\OO\) and
disintegrate with central character \(\psi_0(z\,\cdot)\), \(z\ne0\).
Restrict \(z\) to a compact annulus. The determinant acts on the center
by a nonzero integral power, as follows from the grading. For a
nonvanishing coefficient the determinant valuation of \(m\) thus
belongs to a fixed finite set. Compact invariance reduces to
\(m=a_r b\) with
\[
             a_r=\operatorname{diag}(p^r,p^{-r}),\qquad
             r\geq0,\qquad r=h(m)+O(1),
\]
where \(b\) ranges over a finite list of diagonal matrices. Absorb
unit factors by rotating \(n\). The vectors \(v,\pi(b)v\) have
common compact open stabilizers in \(N\) and in \(S\) for this
truncation.

On almost every fiber push out the Heisenberg center by
\(c\mapsto\psi_0(zc)\) to the circle, letting the added circle act
by scalars. The two weight polarizations are in perfect duality
via this character of the bracket, since \(z\ne0\) and the
alternating form is nondegenerate. The Stone--von Neumann--Mackey
multiplicity theorem \cite[\S4.1(2)]{Prasad} therefore identifies
the fiber with Schr\"odinger space tensored with a multiplicity
space. The Heisenberg group acts in the first factor.
Choose Weil implementers \cite{Weil} for the symplectic action of
\(S\) there. Dividing the given action of \(s\in S\) by its implementer
leaves an operator in the commutant, hence \(1\otimes\sigma(s)\).
The given action is genuine, so \(\sigma\) has the inverse
projective multiplier.

For precision, one can disintegrate the integrated operators for the
countable algebra of locally constant compactly supported kernels on
\(N\rtimes S\) with rational complex coefficients, using a countable
base of compact open subgroups. Products, adjoints and \(L^1\) bounds
then hold simultaneously on almost every fiber. Averages over decreasing
compact open subgroups tend to the identity there by monotone
convergence. Translation of kernels on their dense ranges gives the
nondegenerate unitary representations on the fibers. Central spectral
projections identify the character as stated.

In logarithmic coordinates the central correction is half the
alternating bracket. The grading gives a Levi-invariant horizontal
splitting. Pair opposite weights in the first layer of the table
in \secref{sec:coordinates}. The positive weights for
\(a_r\) are \(1,3\) for cubics and \(1\) for the plane.
Choose a polarization in which the intertwiner is dilation with the
square root of its absolute Jacobian. Small modulations force bounded
support and small translations force uniform local constancy in the
Schr\"odinger variable. Thus each vector uses a fixed finite space of
scalar test functions, uniformly in the annulus of \(z\). Take
normalized indicators of disjoint small cosets as a basis. Intersecting
the translated and dilated support boxes, using the smaller volume and
the square root Jacobian, bounds each scalar coefficient by
\[
          C p^{-r(\sum_{\ell>0}\ell)/2}
          =
          \begin{cases}
           C p^{-2r}   &\text{for cubics},\\
           C p^{-r/2} &\text{for the plane}.
          \end{cases}
\]
Modulations have absolute value one. The plane requires a further
factor \(p^{-r/2}\) from the multiplicity space.

\paragraph{The unit character on a shell.}
Write \(u(x),l(x)\) for upper and lower elementary matrices,
\(d(x)=\operatorname{diag}(x,x^{-1})\), and
\(w=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\).
Use the following implementing operators, with self-dual measure for
the indicated Fourier transform.
\[
\begin{aligned}
 \mathcal U(x)f(y)&=\psi_0(zxy^2/2) f(y),&
 \mathcal D(x)f(y)&=|x|^{1/2} f(xy),\\
 W f(y)&=\int_F \psi_0(zyt) f(t)\,dt,&
 \mathcal L(x)&=W \mathcal U(-x)W^{-1}.
\end{aligned}
\]
The horizontal operator for \((s,t)\) is modulation by
\(\psi_0(zsy)\) followed in the operator product by the translation
\(f(y)\mapsto f(y-t)\), with scalar \(\psi_0(-zst/2)\).
Conjugation gives the four symplectic actions above. The laws on
each root group and on the diagonal are genuine.

For \(x\ne0\) use the matrix identity
\[
                  u(x)=l(1/x)d(x)w l(1/x).
\]
The corresponding operator identity holds up to a scalar of modulus
one. At \(x=p^{-n}t\), \(t\in\OO^\times\), the scalar depends on \(t\)
through the quadratic residue character to the power \(\ord(z)-n\).
Indeed conjugate \(\mathcal L(-1/x)\mathcal U(x)\mathcal L(-1/x)\)
by \(W^{-1}\) on the left and \(W\) on the right. Completing the
square gives the kernel
\(|x|^{-1/2}\psi_0(zs t'/x)\) of \(W^{-1}\mathcal D(x)WW\) times the
normalized Gaussian integral with coefficient \(zx/2\). Compute on increasing
balls. For a unit \(c\) the sum
\[
 G_k(c)=\sum_{y\bmod p^k}\psi_0(c y^2/p^k)
\]
satisfies \(G_k(c)=pG_{k-2}(c)\) for \(k\geq2\) by summing the last
digit, with \(G_0=1\). Counting square roots gives
\(G_1(c)=(\frac{c}{p})G_1(1)\). Enlarging the ball changes \(k\) by
two. This proves the asserted unit dependence, also for the inverse
multiplier.

\paragraph{Ball projections.}
In the scalar basis just used, each multiplicity vector is fixed by
sufficiently small upper and lower groups and diagonal units. Indeed
the displayed implementers fix the scalar functions there, with
uniform indices by the annulus condition and Fourier support. Resolve
the finite unit quotient into characters, preserving the small root
stabilizers. Let \(v_0\) be one such vector with diagonal unit
character \(\chi\). For large \(n\) the two lower factors in the
coefficient of \(\sigma(u(p^{-n}t))\) against \(v_0\) disappear.
Move the unit diagonal to the test vector. Up to inversion the
dependence on \(t\) is
\[
                  \chi(t)\left(\frac{t}{p}\right)^{\ord(z)-n}.
\]
At least one parity of \(n\) therefore has zero shell average.

Let \(M_n\) be the squared norm of the projection of \(v_0\) onto the
invariants under \(u(p^{-n}\OO)\) in \(\sigma\). This is the ball
average of the coefficient. It is nonincreasing, and at the vanishing
parity \(M_n=M_{n-1}/p\). Hence \(M_n\leq C p^{-n/2}\norm{v_0}^2\).
Conjugation by \(w\) gives the same bound for the lower group. The
finite character decomposition costs a fixed factor. Conjugation by
the diagonal on the lower operators is exact, so \(\sigma(a_r)\)
takes an \(l(p^c\OO)\)-fixed vector to one fixed by
\(l(p^{c-2r}\OO)\). Project the test vector onto this last space.
Taking square roots gives the additional \(O(p^{-r/2})\) in the
coefficient, times the two norms. The constants are uniform for the
finitely many stabilizers and valuations under consideration. Sum
over the finite scalar coordinates and integrate by Cauchy--Schwarz.
This proves \eqref{eq:translate} on the last spectral summand.

\subsection{Positive convolution powers}

The spherical function \(\Xi_M\) of normalized unramified induction
from the trivial unitary character of the Levi torus is positive.
At elementary distance \(k=2h(m)\) it is
\[
                  \Xi_M(m)=p^{-k/2}\left(1+k\frac{p-1}{p+1}\right)
\]
by the rank-one spherical formula \cite{Mac}. In particular it
majorizes \(p^{-h(m)}\).

For \(T=C_\lambda\), apply \eqref{eq:translate} to the nonnegative
convolution kernel \(T^{*2s}\), where this exponent denotes the
\(2s\)-fold product. The sum against \(\delta^{1/2}\Xi_M\) is its
spherical eigenvalue at the trivial \emph{normalized parameter} of
\(\GG(F)\). In fact induce the Levi principal series normally from
\(P\), extending trivially over \(N\). At \(b=nm\) the spherical
vector takes the value \(\delta(b)^{1/2}\) times the Levi action of
\(m\) on its spherical vector. Evaluate the Hecke action at the
identity and pair with that vector. Transitivity of normalized
induction proves the assertion. Consequently
\[
              \norm{L(T)^s v}^2\leq C(p,v)\Sat(T)(1)^{2s}.
\]
The spectral theorem excludes spectral mass outside
\([-\Sat(T)(1),\Sat(T)(1)]\) for a dense set of vectors. Thus
\(\norm{L(T)}\leq\Sat(T)(1)\), uniformly bounded for fixed \(\lambda\)
by the formula below. This proves Lemma~\ref{lem:local}.

\section{Two reciprocal recurrences}\label{sec:recurrences}

\paragraph{The spherical polynomials.}
Normalize \(K_p\) to volume one. Put \(r=p^{-1}\) and write \(e^v\)
for the monomial of a coweight. Under the Satake isomorphism
\cite{Satake}, Macdonald's formula \cite{Mac} gives
\[
 \Sat(C_\lambda)=P_\lambda
   =\frac{1}{W_\lambda(r)}
     \sum_{w\in W}w\left(e^\lambda\prod_{\gamma>0}
       \frac{1-r e^{-\gamma^\vee}}{1-e^{-\gamma^\vee}}\right),
\]
where \(W_\lambda(r)=\sum_{w\lambda=\lambda} r^{\ell(w)}\).
For later calculations in both \(G_2\) and \(A_2\), take the
simple coroots \(c_1=(2,-m),c_2=(-1,2)\), with \(m=3,1\)
respectively. The positive coroots \(\mathcal D^+\) have half-sum
\(\delta_*=(1,1)\). Clearing the Weyl denominator gives
\begin{equation}\label{eq:alternant}
 P_\lambda=
 \frac{ e^{-\delta_*}
  \sum_{w\in W}(-1)^{\ell(w)} w\left(
      e^{\lambda+\delta_*}\prod_{c\in\mathcal D^+}(1-r e^{-c})
                                    \right)}
 { W_\lambda(r)\prod_{c\in\mathcal D^+}(1-e^{-c})}.
\end{equation}
The reflections are \(v\mapsto v-v_i c_i\). In orbit sums the
formula is triangular with leading coefficient one. On each fixed
finite dominance ideal the numerator has bounded coefficients for
\(0\leq r\leq1/2\), the Weyl denominator is fixed and
\(W_\lambda(r)\geq1\). Thus the coefficients and those of the
triangular inverse are bounded there.

For \(d=d_i\) and any representative \(\chi_p\) of the Satake
parameter define
\[
        \mathcal C_i(Z)=\prod_{v\in Wd}(1-\chi_p(v)Z)
                       =\sum_{k=0}^6 c_{p,k} Z^k .
\]
Both orbits have six elements in opposite pairs. In particular
\(c_{p,0}=c_{p,6}=1\) and \(c_{p,k}=c_{p,6-k}\).
Each coefficient is the eigenvalue of a bi-\(K_p\) kernel \(h_k\)
which is a uniformly bounded linear combination of a fixed finite
list of \(C_\lambda\). This follows by triangular inversion before
evaluation at \(\chi_p\).

\paragraph{A parahoric identity.}
Distinguish \(J=P\cap K_p\) from the compact open group \(J^+\) of
elements of \(K_p\) reducing into the parabolic modulo \(p\).
Set \(a=d(p)\). On \(J^+\)-fixed vectors let \(\Theta\) be the
\(J^+\) double coset of \(a\) with weight \(p^{-D_i/2}\) per vertex,
dividing the kernel by \(\vol(J^+)\). For right translation \(R\)
and \(\vol(N(\OO))=1\) we have
\begin{equation}\label{eq:theta}
 \Theta^k f=p^{kD_i/2}\int_{N(\OO)}R(n a^k)f\,dn .
\end{equation}
Indeed \(J^+\) factors into the upper radical, Levi units and the
opposite radical of level one. In \(J^+\cap aJ^+a^{-1}\) only the
upper radical is restricted, to \(aN(\OO)a^{-1}\). The index is
\(p^{D_i}\). Representatives for the right \(J^+\)-cosets are \(na\).
Their successive products enumerate the digits of \(N(\OO)\) modulo
\(a^kN(\OO)a^{-k}\), with no normality requirement.

\begin{proposition}\label{prop:kernel}
For either omitted root and \(p>3\), the right \(K_p\)-invariant
kernel satisfies
\[
                 F_0=\sum_{k=0}^6\Theta^k*h_k=0,
\]
where \(\Theta^0\) is the \(J^+\) averaging idempotent. Thus the
sextic identity acts on arbitrary vector-valued vertex functions,
with the spherical coefficient applied first in each term. It
requires no separation of the Satake parameters.
\end{proposition}
\begin{proof}
In the normalized unramified principal series from the upper Borel
\(B_0\), Iwasawa and finite Bruhat decomposition identify the
\(J^+\)-fixed vectors with their six coordinates \(f(w)\), using the
shortest representatives of \(W/W_{M_i}\). We prove triangularity of
\(\Theta\) with diagonal \(\chi_p(wd)\). Write \(n=n_+ n_-\) using
first the root groups sent positive by \(w\), then those sent
negative. Each list is closed under addition of roots, and the
product coordinates give product Haar measure. All inversion roots
are in the radical by minimality. In \(f(wna)\) the first factor
disappears by upper equivariance.

For the second factor consider the flag
\[
       (w n_- a)^{-1} B_0=(a^{-1}n_-^{-1}a) w^{-1}B_0 .
\]
It lies in the Bruhat cell of \(w^{-1}\) with the indicated inversion
coordinates. Integral reduction can only decrease its position, and
preserves the cell precisely when these coordinates are integral.
Indeed the cell is affine space over \(\OO\) by the ordered root
charts and is open in its Schubert closure, with complement the
smaller cells. Properness extends the flag to an \(\OO\)-point,
which remains in the closure. If the special point lies in the cell,
the entire \(\OO\)-point factors through it, so the inverse chart
gives integral coordinates. The converse follows from the chart.
After inversion the parahoric index uses the left Levi Weyl coset.
A smaller cell cannot give the same index since \(w^{-1}\) is
shortest in its left coset.

The diagonal contribution has proportion \(p^{-s(w)}\), where
\[
 s(w)=\sum_{\gamma>0,\ w\gamma<0}\gamma(d),\qquad
 \rho(wd)=D_i/2-s(w).
\]
On it the value is \(p^{-\rho(wd)}\chi_p(wd)f(w)\) by Borel
equivariance. Formula \eqref{eq:theta} thus gives the claimed
diagonal. For reference, in increasing length the two rows of
\(s(w)\) are
\[
\begin{array}{c|rrrrrr}
 \ell(w)&0&1&2&3&4&5\\ \hline
 d_\alpha&0&1&4&6&9&10\\
 d_\beta &0&1&2&4&5&6
\end{array}
\]
Opposite pairs give product one and an inversion-invariant multiset
of eigenvalues. Thus \(\mathcal C_i\) is the characteristic
polynomial and Cayley--Hamilton applies even at collisions.

On the spherical vector each \(h_k\) acts by \(c_{p,k}\), so \(F_0\)
kills that vector for every unitary inducing character. The spherical
kernel \(F_0^\ast * F_0\) has Satake transform zero on the compact
parameter torus, hence zero as a Laurent polynomial. Injectivity
and evaluation at the identity give \(\norm{F_0}_2^2=0\).
Local constancy gives pointwise vanishing. The resulting identity
uses only finite sums.
\end{proof}

\paragraph{Real shifts.}
Use the same rational \(a\) on \(\Gamma_P\backslash G\) and put
\[
          U_p f(g)=p^{-D_i/2} f(ag),\qquad B_p=U_p^* .
\]
The dilation has covering degree \(p^{D_i}\) by the graded lattice,
so \(U_p\) is an isometry. Its adjoint sums with the same weight at
\(n a^{-1}g\) for \(n\in N(\Z)\backslash a^{-1}N(\Z)a\). Hence
\(B_p U_p=I\) and \(Q_k=U_p^k B_p^k\) averages over the analogous
enlargement at level \(k\), with left cosets throughout. We suppress
\(p\) on the projections.

At \(g\) assign to \(sK_p\) the value at \(s^{-1}g\), moving the
mark with it. Choose rational representatives in \(P\) integral away
from \(p\) by \secref{sec:coordinates}. In \eqref{eq:theta} choose
\(n\) integral by reduction of its root coordinates. Inversion of
\(na^k\) gives \(a^{-k}n^{-1}g\) as the new argument, exactly the
list for \(B_p^k\). On the scalar lift \(f\) of \(\psi\) the
spherical equations hold at every vertex. Proposition~\ref{prop:kernel}
therefore gives
\begin{equation}\label{eq:recurrence}
                     \sum_{k=0}^6 c_{p,k} B_p^k f=0 .
\end{equation}
The same deduction applies to sections with the pullbacks of
\secref{sec:equations}, where we prove independence of lifts and
composition.

\paragraph{The unitary model.}
Let \(\Lambda=P(\Z[1/p])\) act diagonally on \(G\times P(F)\) on
the left. Give the quotient the measure induced by Haar on \(G\)
and left Haar on \(P(F)\). Right translation by \(b\) in the local
factor multiplied by \(\delta(b)^{-1/2}\) is unitary, since the left
measure of a set translated on the right changes by \(\delta(b)^{-1}\).
By \(\Lambda J=P(F)\), evaluation at the identity identifies the
\(J\)-fixed space isometrically with \(L^2(\Gamma_P\backslash G)\).
In \(L(T)\) the two modular factors cancel, giving ordinary real
evaluations. In this model \(U_p\) is \(\pi(a^{-1})\) on \(J\)-fixed
vectors and preserves that space since \(aJa^{-1}\subset J\).

It follows that \(Q_k\) projects onto \(a^{-k}Ja^k\)-invariants
inside the \(J\)-fixed space. The decreasing limit \(Q_\infty\)
projects onto \(N(F)\)-invariants there, since the enlargements
exhaust the radical while retaining the Levi units. In the real model
this is the constant term along the radical. Indeed the union of the
fractional radical lattices is dense. Invariance under these
translations of a locally square integrable lift implies invariance
under all translations by local \(L^2\) continuity. Conversely the
constant terms are fixed. Gap cutoffs commute with all the averages.
For finitely many primes use the product of the local groups as in
\secref{sec:coordinates}. Compressed translations at one prime commute
with the projections at the others, and the projections at distinct
primes commute.

\paragraph{A bound on coefficients at a given height.}
There is a fixed \(L\geq6\) such that each branch of each \(h_k\)
from a gap \(D\) reaches a gap in \([p^{-L}D,p^L D]\).
A representative \(s\in P(\Q)\) integral away from \(p\) of bounded
Cartan type at \(p\) has bounded \(p\)-denominators in its adjoint
matrix and inverse. The Levi action and inverse on layer one are
subquotient matrices in a fixed integral basis. The corresponding
lattices therefore lie between \(p^L\Lambda_1\) and
\(p^{-L}\Lambda_1\) independently of the numerators. Apply the
successive minimum after \(l^{-1}\).

One can take \(L=12\). The largest root evaluation in type \((a,b)\)
is \(3a+2b\). By reciprocity at most three members of an orbit are
needed in each sum defining a coefficient. Each pairs with any root
by at most three in absolute value. Passing to the dominant
representative and then to lower dominant terms cannot exceed this
bound of nine for the highest root, whose pairings with the
simple coroots are \(0,1\). Direct inversion in \texttt{verify.py}
gives the sharper maxima \(6,4\) for \(d_\alpha,d_\beta\),
respectively.

The lift \(f\) of \(\psi\) has zero constant term also after a gap
cutoff. Cut the input at \(D>R/p^L\) and keep the output on \(D>R\).
There it still equals \(c_{p,k}f\) by the branch bound and the Hecke
equation. Lemma~\ref{lem:local} and triangular inversion give
\begin{equation}\label{eq:cut}
      |c_{p,k}|^2 S(R)\leq C S(R/p^L),\qquad R/p^L\geq R_0 .
\end{equation}
Only the cut functions require finite norm on this infinite cover.

\section{Uniform bounds for the two tails}\label{sec:tails}

\begin{proposition}\label{prop:tails}
For either parabolic mark there are absolute constants
\(\delta_0>0\), \(b>0\) and \(C\) such that
\[
             S(R)\leq C R^{-\delta_0}(1+\log R)^b
                  \qquad (R\geq R_0)
\]
uniformly over the eigenfunctions of the theorem.
\end{proposition}

\begin{proof}
Take
\[
 \delta_0=\frac{1}{10(L+6)}=\frac{1}{180},\qquad A=10(L+6)=180,
\]
and set
\[
 F(R)=R^{-\delta_0}(1+\log R)^b ,
\]
with \(b\) a large integer to be fixed. Unless \(S=0\), the initial
bound of \secref{sec:coordinates} and continuity give a positive
maximum of \(S/F\). Suppose its location \(R\) is large in terms of
\(b\) and the fixed constants. Set \(P=R^{1/A}\). There are
\(\gg P/\log P\) primes in \([\sqrt P,P]\) outside the fixed finite
exceptional set, by the Chebyshev estimates. Set
\[
       \sigma=\delta_0-\frac{b}{1+\log R},\qquad 0<\sigma<\delta_0 .
\]
Maximality and \eqref{eq:cut} give \(|c_{p,i}|^2\leq C p^{L\delta_0}\).
For \(0\leq i\leq6\) use the weights
\[
      w_{p,i} = |c_{p,i}|^2 p^{+\sigma i}
               \leq C p^{(L+6)\delta_0}.
\]
For an integer \(d'\) with \(1\leq |d'|\leq6\), put
\(x=d'\log p/(1+\log R)\). For large \(R\) one has
\(1/(3A)\leq |x|\leq1/4\). By \(\log(1+x)-x\leq-x^2/3\),
\[
 \frac{F(Rp^{d'})}{F(R)}
 =p^{-\sigma d'}\exp\bigl(b(\log(1+x)-x)\bigr)
 \leq p^{-\sigma d'}e^{-\kappa b},\qquad
 \kappa=\frac{1}{27A^2}.
\]

Group the primes by dyadic size and by the simultaneous dyadic bins
of all \(\max(1,w_{p,i})\), with a singleton at one. Some group has
\(N\gg P/(\log P)^9\) primes. Use \(W_i\) for the upper bin endpoints.
For large \(R\),
\[
                 W_0=1,\qquad W_i\leq C P^{1/10}\leq N .
\]
For each of these primes split a cutoff by the orthogonal projections
\(E_k=Q_k-Q_{k+1}\), \(k\geq0\). Products of these projections give
a joint decomposition since \(Q_\infty\) vanishes at every prime
on the cutoff. For a multi-index \(e=(e_p)\in\Z_{\geq0}^N\), write
\(M_e(T)\) for the squared mass above \(T\) at that index. Then
\(\sum_e M_e(T)=S(T)\). In particular each \(M_e(T)\) is
nonincreasing in \(T\), since the projections commute with cutoffs.

Let
\[
 b_i(e)=\#\{p:e_p\geq i\},\qquad b_0(e)=N,
\]
and choose \(j\) maximizing \(W_j b_j(e)\), preferring zero in a tie.
The maximum is at least \(N\). We have \(w_{p,j}\geq W_j/2\) at
every prime. Indeed if \(W_j=1\) then the tie rule gives \(j=0\).
This choice allows every coordinate of \(e\) to be positive.

For each of the \(b_j(e)\) eligible primes apply
\eqref{eq:recurrence} at output level \(e_p-j\) above \(Rp^j\),
keeping all other levels fixed. With \(\chi(T)=\one_{\{D>T\}}\),
\[
\begin{aligned}
  \chi(T)B_p^i&=B_p^i\chi(T/p^i),& E_k B_p^i&=B_p^i E_{k+i},\\
  \norm{\chi(T)B_p^i E_{k+i}u}
      &=\norm{\chi(T/p^i)E_{k+i}u}.
\end{aligned}
\]
These identities follow from \(B_p U_p=I\), \(Q_i=U_p^iB_p^i\), the
commutation of cutoffs with \(Q_i\), and \(D(ag)=pD(g)\).
Thus the \(i\)-th term reads level \(e_p+i-j\) above \(Rp^{j-i}\).
All terms can be computed on the common cutoff \(R/P^L\), which
exceeds \(R_0\) for large \(R\) since \(A>L\). Move the \(j\)-th
term to the other side. Cauchy--Schwarz gives, with \(\mathbf e_p\)
the coordinate vector at \(p\),
\[
 M_e(R)\leq6\sum_{i\ne j}
       \left|\frac{c_{p,i}}{c_{p,j}}\right|^2
       M_{e+(i-j)\mathbf e_p}(Rp^{j-i}).
\]

Average over the eligible primes and sum over \(e\). For fixed \(i,j\)
and new index \(e'=e+(i-j)\mathbf e_p\), there are at most \(b_i(e')\)
preimages since \(e'_p\geq i\) and \(p\) determines \(e\). Moreover
\[
 W_i b_i(e')\leq W_i(b_i(e)+1)\leq 2 W_j b_j(e),
\]
by maximality and \(W_i\leq N\leq W_j b_j(e)\). The positive exponent
in the definition of \(w_{p,i}\) gives exactly
\[
 \left|\frac{c_{p,i}}{c_{p,j}}\right|^2
       =\frac{w_{p,i}}{w_{p,j}}\,p^{\sigma(j-i)} .
\]
Including \(6/b_j(e)\), the coefficient per preimage is at most
\(24p^{\sigma(j-i)}/b_i(e')\). Minimize \(p^{j-i}\) at \(p_0\),
the smallest prime of the group for \(j>i\) and the largest for
\(j<i\). Use this smaller threshold throughout. The prefactor costs
at most \(2^{6\delta_0}\) relative to \(p_0\). Sum over preimages
and then over \(e'\). For either sign the total for this pair is at most
\[
 24\cdot2^{6\delta_0} p_0^{\sigma(j-i)} S(Rp_0^{j-i})
       \leq 24\cdot2^{6\delta_0}e^{-\kappa b}S(R).
\]
For the \(42\) ordered pairs take \(b=1000 A^2=32\,400\,000\).
Their total multiplier is at most
\[
 42\cdot24\cdot2^{6\delta_0}e^{-\kappa b}
   =42\cdot24\cdot2^{1/30}e^{-1000/27}<1
\]
since \(42\cdot24\cdot2<2^{36}\) and \(1000/27>36\). This
contradicts positivity at a large maximum. On the remaining fixed
bounded interval \(S\leq1\), proving the proposition.
\end{proof}

The tail of \(H\) beyond \(C R^{L_0}\) is bounded by the sum of
the two tails at \(R\) by \secref{sec:coordinates}. Thus for every
\(0<\epsilon<\delta_0/L_0\) we have
\[
                    \sup_\psi\int_X H^\epsilon|\psi|^2\,dm<\infty .
\]
This proves tightness and uniform integrability of every fixed
power of \(\log H\), also after the bounded right displacements of
\secref{sec:packets}.

\section{Spherical identities and amplification}\label{sec:algebra}

Write \(S_1,S_2\) for the sums of the six monomials in the dual short
orbit \(Wd_\beta\) and long orbit \(Wd_\alpha\), respectively. In
the notation \(C(a,b)=C_{(a,b)}\), the formula of
\secref{sec:recurrences} gives
\[
\begin{aligned}
 T=C(0,1)&\longmapsto S_1+1-r^3,\\
 Z=C(1,0)&\longmapsto S_2+(1-r^2)S_1+2-r-r^2 .
\end{aligned}
\]
Put \(S_3=S_1^3-3S_1S_2-9S_1-6S_2-12\).
For \(d_\beta\) take \((x,y)=(S_1,S_2)\), and for \(d_\alpha\)
take \((x,y)=(S_2,S_3)\). In either case the sextic coefficient
vector, before evaluation, is
\[
          (1,-x,x+y+3,4-x^2+2y,x+y+3,-x,1).
\]
Indeed the short orbit consists of the three monomials at
\((0,1),(1,-2),(-1,1)\) and their inverses. The three multiply to
one and their six ordered ratios form the long orbit. Take a cyclic
triple of those ratios and its inverse for the second sextic.
The next ordered ratios have sum equal to the sum of the cubes of
the original six monomials, namely \(S_3\) by the cubic power-sum
identity. Multiplication of the two cubic factors gives the vector.

For real Hecke eigenvalues the constant coefficient of
\(\mathcal C_i(z)\mathcal C_i(z^{-1})\) is \(\sum_k c_{p,k}^2\geq2\).
This allows collisions and gives no size bound on individual roots.

\begin{lemma}\label{lem:amplifier}
At each good prime one of \(T,Z,C(0,2)\) has eigenvalue of absolute
value at least \(c_0=1/10\) on a given spherical eigencharacter with
real eigenvalues.
\end{lemma}
\begin{proof}
Multiplication of the spherical polynomials and triangular inversion
give
\[
 T^2=C(0,2)+(1+r)Z+(1+r+r^2-r^3)T
              +(1+r+r^2+r^3+r^4+r^5)I .
\]
If the three absolute values were below \(1/10\), moving all terms
other than the identity to one side would give a value of modulus at
most \(1/100+(1+3/2+1+1/2+1/4)/10<1\). This is impossible.
\end{proof}

Write \(c_{\rm amp}=c_0=1/10\) for this lower bound, keeping
\(c_{p,0}=1\) for the recurrence. The sum of the three squared
eigenvalues is at least \(c_{\rm amp}^2\). By \eqref{eq:alternant}
any product of two selected operators at one prime has a bounded
number of normalized Cartan terms with bounded coefficients. These
identities hold also for limits of eigencharacters at fixed primes.

\section{Packets and singular directions}\label{sec:packets}

Use \(\g=\kk\oplus\pp\) from \secref{sec:intro} with its
symmetric-space metric and identify tangent and cotangent variables
using this metric. We have \(\dim\pp=8\). Write \(h\) for the inverse
square root of the positive Laplace eigenvalue. Choose a real radial
\(b\in C_c^\infty(\pp)\) of \(L^2\)-norm one. For
\(b_h(v)=h^{-2}b(v/\sqrt h)\) set
\[
 J_h(g,\xi)=(2\pi h)^{-4}\int_{\pp} e^{-\ii\ip{\xi}{v}/h}
                   b_h(v)\psi(g\exp v)\,dv .
\]
By Plancherel and right invariance, \(|J_h|^2\,dm(g)\,d\xi\) has mass
one. Its projection on a compactly supported Lipschitz spatial test
differs from the corresponding integral for \(\psi\) by \(O(\sqrt h)\)
times the Lipschitz constant. The height bound persists under the
bounded right shifts. Differentiating before Fourier transformation
bounds the second moment of \(\xi\) uniformly, since the \(L^2\)
gradient of \(\psi\) is \(O(h^{-1})\) and
\(h\norm{\nabla b_h}_2=O(\sqrt h)\). The packet is covariant under
changing the frame by \(K\). Tightness therefore gives subsequential
probabilities \(\rho_0\) on the cotangent bundle. One may do the local
orbifold calculations on a torsion-free principal congruence cover and
descend with probability normalization.

\paragraph{Joint symbols.}
By polar decomposition and restriction of invariant polynomials for
symmetric spaces \cite{KR}, each \(K\)-orbit in \(\pp\) meets the
closed chamber in \(\mathfrak a\) in a single point. In orthonormal
complex coordinates
\(z\) on its plane with one wall real, the Weyl group is dihedral of
order twelve. The polynomials
\[
                      p_2=|z|^2,\qquad p_6=\RePart(z^6)
\]
extend to invariant polynomials on \(\pp\). They separate ordered
points since \(\cos(6\theta)\) is strictly decreasing for
\(0\leq\theta\leq\pi/6\). Use the positive Laplacian and a formally
self-adjoint invariant operator of order six with this principal
symbol, scaling by \(h^2,h^6\), respectively. For the latter contract
covariant derivatives with the parallel invariant tensor and take the
formally self-adjoint part, with the sign fixed by the symbol.
Write \(P_{j,h}\psi=e_j\psi\), \(j=2,6\), so \(e_2=1\).

\paragraph{The packet test calculation.}
For \(f\in C_c^\infty(T^*Y)\) integration against the packet density
defines the quadratic form of a bounded operator \(A_h(f)\).
In local coordinates on half-densities the phase of the kernel is
\[
               \xi\cdot\bigl(V(q,y)-V(q,y')\bigr)/h ,
\]
where \(V(q,y)\) is the tangent logarithm in an orthonormal frame
at \(q\). Use as frequency paired with \(y-y'\) the transpose of the
segment average of the \(y\)-derivative of \(V\) applied to \(\xi\).
This change is smooth and invertible on the support for small \(h\).
Removing \((2\pi h)^{-8}\), the amplitude is an integral over \(q\)
of the two bumps, the test and smooth Jacobian and density factors.
At \(y'=y\) put \(q=y+\sqrt h\,w\). If \(d\) is the local metric
density, the determinant of the derivative of \(V\) at the center
has absolute value \(d\). To leading order the spatial Jacobians,
frequency Jacobian, center measure and half-densities give
\(d^2 d^{-1} d d^{-1}=d\). The squared bump integral is \(1/d\).
Thus the diagonal amplitude is \(f+O(\sqrt h)\) in coordinates,
with all fixed derivatives.

After also setting \(y'=y-\sqrt h\,u\) the rescaled amplitude has
bounded derivatives and bounded support in \(u\) and frequency.
Taylor expand in \(y'-y\) to degree six and integrate by parts in
frequency. The term of degree \(k\) gives a left symbol
\(O(h^{k/2})\) in fixed symbol seminorms. The remainder kernel, even
with up to six \(h\)-scaled derivatives on either side, is bounded by
\[
             C_N h^{7/2}h^{-8}(1+|y-y'|/h)^{-N}.
\]
Indeed the seven amplitude derivatives cost at most \(h^{-7/2}\)
before seven integrations by parts. Further frequency derivatives
obey the same bounds. Fixed outer cutoffs equal to one near the
support give negligible separated kernels. Integrate rows and columns
to bound the operator norm. The differential product rule on the left
and integration by parts on the right now give, on fixed compacta,
\[
\begin{aligned}
 A_h(f)P_{j,h} &= A_h(fp_j)+O_{L^2\to L^2}(\sqrt h),\\
 \frac{\ii}{h}[P_{j,h},A_h(f)] &=
                  A_h(\{p_j,f\})+O_{L^2\to L^2}(\sqrt h).
\end{aligned}
\]
The order-zero products cancel in the commutator, one differentiation
gives the Poisson bracket and two cost \(O(h^2)\) before division by
\(h\).

Choose a test of positive limiting integral. The first identity bounds
\(e_j\). By formal adjointness the expectation of the left side in the
second identity is \(2\ImPart(e_j)/h\) times the packet expectation of
\(f\), so these scalars too are bounded. Pass to a subsequence. The
limit is supported where \(p_j=\lim e_j\), and
\[
       \int\{p_j,f\}\,d\rho_0=\beta_j\int f\,d\rho_0,\qquad
       \beta_j=\lim 2\ImPart(e_j)/h .
\]
In a frame of momentum \(\xi\) the Hamiltonian flow translates on the
right by \(\exp(t\nabla p_j(\xi))\), keeping momentum fixed. Indeed
the connection given by the compact component of the Maurer--Cartan
form is metric and torsion free since \([\pp,\pp]\subset\kk\).
The polynomials are parallel and their gradients commute with \(\xi\),
as one sees on the chamber. The flows are complete. Testing along a
finite flow interval gives \(e^{t\beta_j}\rho_0\) as the transported
measure. Finite nonzero mass forces \(\beta_j=0\).
Thus a limiting joint direction is the unique unit chamber point
with \(p_6=\lim e_6\), including either endpoint of the chamber arc.

\paragraph{Ordered frames.}
In the degenerate setting of \cite{Sil}, to build a Hilbert-valued
packet with exact vector Hecke equations directly on ordered frames,
choose a measurable \(k(\xi)\in K\) with
\(\Ad(k(\xi)^{-1})\xi\) in the fixed closed chamber of
\secref{sec:intro}, by compactness and measurable selection.
Along a subsequence with limiting joint direction let \(K_0\) be the
compact stabilizer of the unique limiting chamber point. The ordered
frame probability is the image of \(|J_h|^2\,dm\,d\xi\,dl\) under
\[
             (g,\xi,l)\longmapsto \Gamma g k(\xi)l ,
\]
where \(dl\) is Haar probability on \(K_0\). At the limiting shell
every limit of diagonalizers along a convergent sequence diagonalizes
the limiting momentum. Thus the coset modulo \(K_0\) is continuous
there. Tightness and restriction to compacta give the uniform frame
lift \(\mu\) of \(\rho_0\), with the required spatial projection.

The gradients at the ordered point are fixed by \(K_0\), so their
flows preserve \(\mu\). In the open chamber the angular derivative of
\(p_6\) on the unit circle is \(-6\sin(6\theta)\ne0\). The two
gradients then span the diagonal plane. At a wall they span the line
of that wall. Hence one of the two cocharacter directions is always
available. From now on \(D\) alone denotes the time generator.
We retain \(D(g)\) for the parabolic gap.

\begin{proposition}\label{prop:packets}
Along any subsequence with limiting joint spectral direction the
ordered frame probabilities are tight. Every limit \(\mu\) is a
probability integrating \(\log H\), projects to the corresponding
spatial limit and is invariant under \(a_t=\exp(tD)\) for all real
\(t\), with \(D\in\{d_\alpha,d_\beta\}\) chosen along the limiting
wall in the singular case. Before passage to the limit their
densities are squared norms of unit \(L^2\) sections satisfying the
original Hecke equations exactly.
\end{proposition}
\begin{proof}
The height moment from \secref{sec:tails} survives the bounded
shifts and passes to limits by truncation. The packet calculation
and \(K_0\)-average above give the projection and flow assertions
on any further extraction. Changing \(g\) in that average gives
the section with values in \(L^2(\pp\times K_0,d\xi\,dl)\),
\[
             F_h(g)(\xi,l)=J_h(g l^{-1}k(\xi)^{-1},\xi).
\]
Plancherel gives norm one. All shifts in the integral and the
ordering act on the right, so the left Hecke equations hold
coordinatewise.
\end{proof}

\section{Hecke equations under conditioning}\label{sec:equations}

Let \(\Delta=\GG(\Q)\) act by left multiplication on \(G\).
For a frame probability \(\nu\) write \(\widetilde\nu\) for its
counting lift to \(G\) and set
\(\nu_r(E)=\widetilde\nu(rE)\), \(r\in\Delta\). Fix positive
weights \(a_r\) with \(\tau=\sum_r a_r\nu_r\) locally finite, by
a compact exhaustion. Since \(\nu_r(dE)=\nu_{rd}(E)\), \(\tau\)
is quasi-invariant under \(\Delta\). Write
\(J_d=d[\tau(d\,\cdot)]/d\tau\) for \(d\in\Delta\).

\paragraph{The lifted equations.}
For \(\nu=\mu\) there are, at almost every \(g\), vectors \(v_r(g)\)
in a common Hilbert fiber with Gram matrix \(B_{rs}(g)\) such that
\[
\begin{aligned}
 \norm{v_r}^2&=\frac{d\nu_r}{d\tau},&
 v_{\gamma r}&=v_r\quad(\gamma\in\Gamma),\\
 B_{rs}(dg)J_d(g)&=B_{rd,sd}(g).
\end{aligned}
\]
Here \(dg\) inside a function denotes group multiplication. At every
index \(r\) the vector Hecke equations hold for all normalized Cartan
sums. Explicitly, for left representatives \(b\) with weights
\(t_b\) in such a sum, we have
\[
            \sum_b t_b v_{br}=\lambda_T v_r ,
\]
where \(\lambda_T\) is the subsequential limit of the eigenvalues.
We call this system, together with the Gram identities, the lifted
equations.

To obtain it, take limits on \(G\) of all Gram entries of the packet
functions of Proposition~\ref{prop:packets} at \(rg,sg\) against
Haar measure normalized over \(X\).
The diagonal limits are the translated counting measures.
Cauchy--Schwarz gives local variation bounds. Each fixed operator has
eigenvalues bounded by its weighted degree. Extract diagonally.
Positivity for rational complex linear combinations gives positive
semidefinite densities relative to \(\tau\), and we complete the
formal span modulo its null space. Change of variables gives
covariance. Each equation has residual of squared norm zero by finite
Gram expansion. Countability gives all identities simultaneously.

Use measurable sections with squared norm integrated against \(\tau\).
Gram--Schmidt on the countable generators gives measurable coordinates.
The isometry from the fiber at \(dg\) to the fiber at \(g\) takes
\(v_r(dg)\) to \(v_{rd}(g)/\sqrt{J_d(g)}\). Multiply this isometry
by \(\sqrt{J_d(g)}\) for the pullback \(L_d\). Thus
\[
 L_d v_r=v_{rd},\qquad L_e L_d=L_{de},\qquad
 \int_E\norm{L_d u}^2\,d\tau=\int_{dE}\norm{u}^2\,d\tau .
\]

\paragraph{Transport on sheets.}
Use equivariant sections on a quotient and integrate on a fundamental
set. Thus \(v_1\) has norm one on \(X\). A rational step \(s\)
integral away from the chosen places reads the section at \(s^{-1}g\)
by \(L_{s^{-1}}\). Replacing \(s\) by another representative of the
same local vertices replaces it by \(s\gamma\), since the right
multiplier is integral at every finite place and hence in \(\Gamma\).
Equivariance removes \(L_{\gamma^{-1}}\). Two steps \(s,t\) give
\(L_{s^{-1}}L_{t^{-1}}=L_{(st)^{-1}}\). Partitioning a finite
correspondence into injective sheets in the integral identity gives
adjoints by reversal with conjugate weights. Cauchy--Schwarz on
each list followed by that identity bounds the norm by \(M\) when
both absolute row and column sums are at most \(M\). The same rules
hold with counting measure on rational marks, transporting the mark
together with the lift.

\paragraph{Shared labels.}
Call a Borel label with values in a standard Borel space \emph{shared}
if its values at \(\Gamma rg\) and \(\Gamma sg\) agree almost
everywhere on the set where both diagonal densities are positive,
for each \(r,s\), even where \(B_{11}=0\). Equivalently it agrees at the two
endpoints on the common part of the counting lifts to every finite
rational correspondence.
The common part is the locus of positive densities of both measures
relative to their sum.

\begin{lemma}\label{lem:conditioning}
For a probability with the lifted equations, almost every conditional
probability given a shared label has the same lifted equations. Any
other shared label remains shared there.
\end{lemma}
\begin{proof}
Let \(b\) be the shared label and \(\pi=b_*\nu\). On \(G\) put
\(\widehat b(g)=b(\Gamma rg)\) at the first \(r\) with \(B_{rr}(g)>0\)
in a fixed enumeration. Such an index exists \(\tau\)-almost surely
since \(\sum_r a_r B_{rr}=1\). The identity
\(B_{rr}(dg)J_d(g)=B_{rd,rd}(g)\) permutes the positive indices.
Sharing makes \(\widehat b\) independent of their order and
\(\Delta\)-invariant on a common invariant conull set.

Use the probability law \(\pi\) as reference on the label space.
Disintegrate downstairs and lift by counting, setting
\[
 \nu=\int\nu_y\,d\pi(y),\qquad
 \tau_y=\sum_r a_r(\nu_y)_r,\qquad
 \tau=\int\tau_y\,d\pi(y).
\]
Indeed partition \(G\) into countably many relatively compact Borel
pieces and, for each \(r\), subdivide into sheets injective under
\(g\mapsto\Gamma rg\). On each sheet the counting formula gives
\(\nu_r=\int(\nu_y)_r\,d\pi(y)\). Since
\(\widehat b(g)=b(\Gamma rg)\) for \(\nu_r\)-almost every \(g\),
the lifted kernels are concentrated on \(\widehat b=y\) almost
surely. Summing proves the last identity. Integrating on a countable
compact exhaustion gives local finiteness of \(\tau_y\) almost
surely. In particular this construction needs no sigma-finiteness
of \(\widehat b_*\tau\). Equivalently, if \(w>0\) makes \(w\tau\)
a probability with conditional kernels \(\kappa_y\) and label law
\(b_0\,d\pi\), then \(d\tau_y=b_0(y)w^{-1}d\kappa_y\).

On these pieces and their rational translates uniqueness over
\(\pi\) gives, simultaneously for all \(r,d\),
\[
            B_{rr}\tau_y=(\nu_y)_r,\qquad
            \tau_y(d\,\cdot)=J_d\,\tau_y .
\]
For the second equality both sides integrate to \(\tau(d\,\cdot)\)
and have the same label by invariance of \(\widehat b\).
Thus the same positive Jacobians and square-root pullbacks work
on the fibers. Localize every Gram entry as \(B_{rs}\tau_y\), using
\(2|B_{rs}|\leq B_{rr}+B_{ss}\). Positivity, covariance and the
vanishing of every finite squared residual hold \(\tau_y\)-almost
everywhere for a common conull set of \(y\), by countability and
the integral formula. Zero diagonal entries force zero rows, so
completion of the Gram span recovers all the linear equations.
For another shared label disintegrate each pair of endpoint measures
together relative to their sum. The two densities on its common
part are unchanged by the same diagonal identities, so their
almost sure label agreement persists.
\end{proof}

Fixed right translations also preserve the lifted equations. If a
fixed real mark \(W\) has \(gW\) rational almost surely, put \(v_1\)
at the mark \(gW\) and zero at every other mark. The marked section
has norm one. At \(g\) every positive index \(r\) must have mark
\(rgW\), even when the base index is zero. Simultaneous left
transport of the marks therefore retains the full equation or makes
every term zero at the proposed starting mark. The set of indices and
rational marks is countable. We apply this observation to parabolics,
Lie spaces and vectors.

\begin{proposition}\label{prop:parabolic}
For a probability with the lifted equations, no fixed real maximal
parabolic has rational transport almost surely.
\end{proposition}
\begin{proof}
The scalar lift in \eqref{eq:cut} required a cutoff. Here the
putative mark already gives a norm-one section \(f\) on
\(\Gamma_P\backslash G\). The transport rules above and
Proposition~\ref{prop:kernel} give \eqref{eq:theta} and
\eqref{eq:recurrence} with pullbacks. In the unitary model of
\secref{sec:recurrences} on \(G\times P(F)\) use the field with
reference \(\tau\) (or \(\tau_y\) after conditioning) in the first
coordinate, \(\Lambda\)-equivariance by the same pullbacks and
left Haar measure in the second. The sheet identity makes the norm
independent of fundamental set. The right local action with its
modular half power is unitary and continuous, first on locally
constant compact open pieces in the local variable and then by
density. Restricting to \(J\)-invariants gives the marked space.
Countable coordinates and standard Borel models give separability.

For each prime \(Q_\infty\) projects onto the unitary part of
\(U_p\), hence commutes with \(B_p\). A \(B_p\)-eigenvector there
would give equal squared masses to all translates by powers of \(p\)
of \(1\leq D(g)<p\) by the cutoff shift identity. Finite norm
forces it to vanish. Since \(c_{p,6}=1\), \eqref{eq:recurrence}
makes the span of the \(B_p\)-iterates of \(f\) finite dimensional.
Its projection onto the unitary part would have an eigenvector
if nonzero. Thus \(Q_\infty f=0\). Lemma~\ref{lem:local} applied to
the coefficient kernels without cutoffs gives a uniform bound for
each \(|c_{p,k}|\).

Choose a band \(u\leq D(g)\leq v\) of positive mass with
\(0<u<v<\infty\). For \(k\geq1\) the norm of \(B_p^k f\) on it is at
most the norm of \(f\) on \(u/p^k\leq D(g)\leq v/p^k\), which tends to
zero as \(p\to\infty\). This contradicts the constant term \(c_{p,0}=1\)
in \eqref{eq:recurrence}.
\end{proof}

\section{Hecke returns along a time interval}\label{sec:returns}

Let \(\nu\) be any probability with the lifted equations. At \(N\)
primes choose the operators in Lemma~\ref{lem:amplifier} with signs
matching their eigenvalues. Let \(\mathcal A\) be their sum. For
a Borel set \(E\), let \(R(E)\) bound, at every starting point in
\(E\), the sum of the absolute product weights of two-step paths
returning to \(E\), counted with multiplicity. For the full section
\(v_1\) we have
\[
 c_{\rm amp}N\nu(E)\leq
    \bigl|\ip{\mathcal A(\one_E v_1)}{v_1}\bigr|,\qquad
 \norm{\mathcal A(\one_E v_1)}^2\leq R(E)\nu(E).
\]
The second bound follows by reversing paths and bounding twice a
product by the sum of squares. Thus
\begin{equation}\label{eq:amplify}
                         \nu(E)\leq\frac{R(E)}{(c_{\rm amp}N)^2}.
\end{equation}
By \eqref{eq:amplify}, for a set \(\mathcal P\) of \(N\) primes, returning
weights \(O(1)\) per repeated prime and \(O(1/(pq))\) per ordered
pair of distinct primes give
\begin{equation}\label{eq:prime-sum}
 \nu(E)\ll N^{-1}+N^{-2}\Bigl(\sum_{p\in\mathcal P}p^{-1}\Bigr)^2 .
\end{equation}
Only the lifted equations enter this estimate and the segment bound
below. Neither stationarity nor a height moment is required.

\subsection{A uniform centralizer count}\label{sec:centralizer}

\begin{lemma}\label{lem:centralizer}
Suppose \(D_0\in\Lie\GG(\Z_p)\) has
\(\tr((\ad D_0)^2)\not\equiv0\pmod p\) at a sufficiently large prime.
In the Cartan sphere of type \((a,b)\), at most
\(C_{a,b}p^{3a+2b}\) vertices \(yK_p\) have
\(\Ad(y^{-1})D_0\in\Lie\GG(\Z_p)\).
\end{lemma}
\begin{proof}
This includes all vertices represented by elements centralizing \(D_0\).
Let \(\lambda=(a,b)\), \(y=k\lambda(p)\) and
\(m_\gamma=\gamma(\lambda)\). The zero type is immediate.
The stabilizer in \(K_p\) of the vertex \(\lambda(p)K_p\) reduces
to the opposite parabolic for \(\lambda\), by preservation of the
weight filtration in a faithful representation. In the inverse image
of that parabolic the big cell factors into the opposite radical,
Levi and positive radical near the identity. Conjugating by
\(\lambda(p)^{-1}\) gives exactly the stabilizer divisibilities
\(p^{m_\gamma}\) in roots of positive grade \(m_\gamma\).

Modulo \(p\) the choice is a flag with \(\Ad(k^{-1})D_0\) in the
opposite parabolic Lie algebra. The kernel of the tangent condition
is the kernel of bracketing with this element on the quotient by the
parabolic. Its dimension is at most one. Indeed the action in the
positive grades is triangular by grade with diagonal given by the
Levi projection. The latter still has nonzero trace of the square of
its adjoint action on \(\g\), since the negative grades act strictly
triangularly. Over an algebraic closure the Levi is a torus or has
rank-one derived group. Triangularize the Levi projection there.
Its toral diagonal is nonzero, and at most one positive root vanishes
on it since distinct positive roots stay nonproportional at all
sufficiently large primes. The same argument applies to the diagonal
blocks on any terminal range of positive grades.

There are \(O(p)\) admissible flags. Cover the flag variety by
finitely many Weyl translates of the big chart, using the Bruhat
cells. In each chart bounded-degree equations in \(d\) coordinates
have Jacobian rank at least \(d-1\) at the solutions. Choose a
nonzero minor of that size, fix the remaining variable and use the
affine B\'ezout bound for isolated nonsingular solutions to the
corresponding \(d-1\) equations. There are boundedly many minors and
\(p\) choices for the remaining variable.

At digit \(s\geq1\), modulo the stabilizer times the level \(s+1\)
congruence subgroup, the free corrections at level \(s\) are
\[
       k\longmapsto k(1+p^s X)\pmod{p^{s+1}},\qquad
                    X\ \text{in grades }m_\gamma>s .
\]
Indeed the congruence quotient is the Lie algebra and the discarded
coordinates are precisely the image of the stabilizer at this digit.
In grades \(m_\gamma>s\) the condition on \(\Ad(k^{-1})D_0\) now
requires divisibility by \(p^{s+1}\). Its linear part in \(X\) is
the preceding bracket projected to these grades. Lower grades cannot
raise grade modulo \(p\). Equivalently the truncated condition is
membership in the vertex Lie lattice plus \(p^{s+1}\) times the
integral Lie lattice, both preserved by the vertex stabilizer.
The triangular argument gives at most \(p\) lifts per digit. There
are at most \(3a+2b-1\) further digits, proving the bound.
\end{proof}

After normalization the bound saves \(p^{-2a-b}\) for every nonzero
shape, with no splitting hypothesis on the centralizer.

\subsection{An exponential bound for returns}\label{sec:segment}

\begin{proposition}\label{prop:segment}
Fix \(D\in\{\pm d_\alpha,\pm d_\beta\}\) in Lie coordinates and
\(a_t=\exp(tD)\). For sufficiently small fixed \(\epsilon_0,\beta>0\)
suppose \(E\) has a center \(x_0=\Gamma g_0\) such that
\(H(x_0 a_{n/2})\leq e^{\beta n}\) and every point of \(E\) has
a representative \(g_0\exp V\) with
\[
        \norm{V}\leq\epsilon_0,\qquad
        \norm{\Ad(a_{-n})V}\leq\epsilon_0 .
\]
Uniformly over these sets, all large \(n\), and all probabilities
\(\nu\) with the lifted equations, there are constants \(c,C>0\)
such that
\begin{equation}\label{eq:segment}
                         \nu(E)\leq C e^{-cn}.
\end{equation}
\end{proposition}
\begin{proof}
Translate \(E\) and \(\nu\) to time \(n/2\). Take a representative
\(g'\) of the translated center attaining the height minimum. The
translated points have representatives \(g'\exp V'\) with \(V'\)
bounded and all its nonzero weight components \(O(e^{-n/2})\).
Indeed \(V'=\Ad(a_{-n/2})V\), and at each nonzero weight one of the
endpoint inequalities gives the estimate, since the smallest absolute
nonzero rate is one.

Put \(P=e^{\gamma n}\) for small \(\gamma>0\). Initially include
every two-step return with both primes at most \(P\) and either step
of any of the three types of \secref{sec:algebra}. Use a terminal
integral translate to reach the indicated lift. In the adjoint
representation the three types have largest root evaluations
\(2,3,4\). Thus each rational return matrix \(R\) has denominator
at most \(P^8\) by integrality elsewhere. In the \(g'\) frame it
is a quotient of two of the indicated exponentials. The zero
weight terms fix \(D\), so with \(Y_0=\Ad(g')D\),
\[
 \norm{R}\leq C e^{2\beta n},\qquad
 \norm{(R-I)Y_0}\leq C e^{(-1/2+\beta)n}.
\]

Clear denominators row by row in the simultaneous system
\((R-I)X=0\) in an integral Lie basis. Select a maximal
independent family of \(k\leq14=\dim\g\) rows and an invertible
pivot minor. Its determinant
has magnitude at least one. For \(k>0\), correcting the pivot
coordinates of \(Y_0\) costs at most the cleared residual times
\(O(e^{(k-1)(8\gamma+2\beta)n})\) by cofactors. Even multiplied by
\(1+\norm{Y_0}\), the error is
\[
        O\bigl(e^{(-1/2+14(8\gamma+2\beta))n}\bigr),
\]
uniformly in the number of returns. Take \(\beta,\gamma\) small
enough to make this tend to zero. The corrected vector still has
nonzero Killing square, also when \(k=0\) and no correction is
needed. Clearing the pivot determinant gives an
integral spanning set of the kernel with norms \(e^{O(n)}\). A
combination with coefficients in \(\{0,1,2\}\) has nonzero Killing
square by interpolation of a quadratic polynomial. Call this vector
\(D_0\). The argument includes an empty system.

Only \(O(1)\) primes in \([\sqrt P,P]\) divide the nonzero integer
\(\tr((\ad D_0)^2)\), by its size. Omit them and the fixed bad primes,
then select the operators. All remaining returns centralize \(D_0\).
We can read vertices using inverse representatives since \(-1\in W\).
For distinct primes \(p,q\) each terminal vertex has a unique
intermediate vertex for that ordered pair by the local product
description. A terminal left coset determines the frame, and the
integral translate used to choose the lift does not change its
inverse vertex. Lemma~\ref{lem:centralizer} therefore bounds the
total normalized returning weight by \(C/(pq)\) for this pair.
For equal primes the convolution is a bounded sum of normalized
shapes, giving \(O(1)\) even with the identity shape. Now
\(N\gg P/\log P\) and \(p\geq\sqrt P\), so \eqref{eq:prime-sum}
gives \(O(N^{-1}+P^{-1})\). This proves \eqref{eq:segment}.
\end{proof}

\section{Conditional entropy and unipotent invariance}\label{sec:entropy}

Suppose that \(\nu\) has the lifted equations, integrates \(\log H\)
and is invariant under the wall flow \(a_t\). We use the
one-flow argument even in a regular limiting direction, where
\cite[Theorem B]{ART} addresses entropy with full diagonal
invariance. Our conditioning label will itself move under time.
The expanding group in right coordinates is the group \(U\) on
which
\[
                       \Delta_t u=a_{-t}ua_t
\]
expands as \(t\) increases. In exponential coordinates its rates are
the positive integers given by the corresponding radical of
\secref{sec:coordinates}.

\begin{proposition}\label{prop:invariance}
For almost every ergodic component of \(\nu\) under the real flow,
the Lie algebra of the right stabilizer meets \(\Lie U\) nontrivially.
It also meets the expanding Lie algebra for the reversed flow
nontrivially.
\end{proposition}

\subsection{The expanding leaf measure is shared}\label{sec:leaf}

Write \(\ell_w u=wu\) on \(U\), and use brackets for a Radon
measure up to positive scalar. We give a version of the leaf
construction of \cite[\S6]{EL} that fixes the relative mass of
all parts of a plaque, even across gaps in its support.

\begin{lemma}\label{lem:leaf}
For a flow-invariant probability on \(X\), there are a Borel
projective measure \(\Phi(x)\) on all of \(U\) and a conull Borel
set \(X_*\) with the following properties. The identity lies in
the support, and centered restrictions represent plaque conditionals
in any prescribed countable family of injective product boxes.
For \emph{any two} points \(x,xw\in X_*\) on one such plaque,
with \(w\) their plaque displacement,
\[
     \Phi(xw)=[(\ell_{w^{-1}})_*\Phi(x)] .
\]
On \(X_*\) simultaneously for all integers \(n\),
\(\Phi(xa_n)=[(\Delta_n)_*\Phi(x)]\). The same holds almost surely
for each fixed real time. The label is shared on every finite
rational correspondence.
\end{lemma}
\begin{proof}
Lift the probability by counting to \(\widetilde\nu\) on \(G\).
Choose a continuous \(w_0>0\) with
\(\int w_0\,d\widetilde\nu=1\), by a locally finite partition of
unity with compact supports and positive coefficients chosen to make
the integrals summable, followed by normalization. In coordinates
\(s(z)u\) from a Borel section of \(G\to G/U\), disintegrate
\(w_0\widetilde\nu\) over its base law \(\sigma\), with probability
kernels \(\rho_z\) on \(U\). Set
\[
 d\lambda_z(u)=w_0(s(z)u)^{-1}\,d\rho_z(u),\qquad
 \Phi(\Gamma s(z)u)=[(\ell_{u^{-1}})_*\lambda_z].
\]
The first formula gives nonzero Radon measures, since the weight
has positive minimum on each compact fiber piece. Integrating them
against \(\sigma\) recovers \(\widetilde\nu\). This representation
is unique up to change of equivalent base measure and inverse
rescaling of the kernels, as is seen by reweighting to a probability.
In a product box the conditional kernel is just the normalized
restriction to its plaque, with a left translation if the local
section changes. In particular one \(\lambda_z\) fixes relative
mass even on disconnected support.

To justify descent, each \(Tg=\gamma g a_n\), \(\gamma\in\Gamma\),
preserves \(\widetilde\nu\) and acts on fibers by
\[
    T s(z)=s(Tz)c_T(z),\qquad u\longmapsto c_T(z)\Delta_n u .
\]
Positivity of \(w_0\) gives \(T_*\sigma\sim\sigma\) on the base.
Uniqueness after undoing the weight identifies the pushforward
of \(\lambda_z\) under this fiber map with \(\lambda_{Tz}\)
projectively for almost every \(z\). Intersect the good base sets
and their translates under the countable group of these maps.
Over this invariant conull set retain \emph{all}
\(u\in\operatorname{supp}\lambda_z\). This condition is Borel by
testing positivity on a countable base of neighborhoods of \(u\).
The resulting set upstairs is invariant and conull. Centering
cancels \(c_T(z)\), so a Borel
fundamental domain gives \(X_*\) and the asserted time covariance.
Normalization on the open unit ball gives a Borel representative
in the standard Borel space of Radon measures. Extend it arbitrarily
off \(X_*\). Centering the same \(\lambda_z\) at \(u\) and \(uw\)
proves the translation formula on the entire group. Adjoining any
one real time to the countable group proves the fixed-time claim.
We may require trivial \(U\)-stabilizers on this set. Almost every
point returns under backward integers to a compact set infinitely
often. A stabilizing \(w\in U\setminus\{1\}\) would give stabilizers
\(\Delta_{-n}w\to1\) there, violating the injectivity bound of
\secref{sec:coordinates}. Intersect with this recurrent set and
its integer translates.

We need a constancy property, also on finite covers with finite
invariant measure \(m'\). For a bounded invariant test \(f\),
its lift is almost surely constant on almost every whole conditional
fiber. Indeed restrict the counting lift to each compact of a nested
exhaustion of \(G\). Couple two samples from the same conditional
probability over \(G/U\), integrating against the finite transverse
measure of the restriction. Each marginal on the cover is bounded
by \(C m'\), by bounded multiplicity on that compact. Approximate
\(f\) by \(F\in C_c\) in \(L^1(m')\). After time \(-n\) the integral
of the absolute difference of the two \(f\)-values is unchanged.
Replacing them by \(F\)-values costs at most
\(2C\norm{f-F}_{L^1(m')}\). The difference of \(F\)-values tends
to zero by contraction of the relative displacement under \(\Delta_{-n}\)
and uniform continuity under right translation. Dominated convergence
and then approximation prove constancy on the restricted fiber.
These conditionals are normalized restrictions of the same
\(\lambda_z\) wherever the restriction has positive mass. Nestedness
therefore gives one constant on the whole fiber. This applies also
to invariant Borel labels by countably many tests.

On a finite rational cover let \(m_1,m_2\) be the two counting
lifts from \(X\), and put \(m'=m_1+m_2\). The invariant densities
\(dm_i/dm'\) are thus constant almost everywhere on the conditional
fibers of the lifted sum. Wherever both constants are positive the
two lifted measures have the sum's projective fiber measure. This
holds almost everywhere on the common part. Upstairs the endpoint
maps are the identity and a rational left multiplication. Each
carries the corresponding counting lift on \(G\) to
\(\widetilde\nu\), by counting all lifts once, and commutes with
right multiplication by \(U\). Uniqueness over \(G/U\) and centering
therefore identify the two endpoint labels there. Countability
gives sharing for all rational correspondences.
\end{proof}

\subsection{From left symmetries to right invariance}\label{sec:symmetry}

Let \(J(x)\) be the closed subgroup of left translations preserving
\(\Phi(x)\) up to scale, and let \(\mathfrak v(x)=\Lie J(x)\). These are
measurable. One can test proportionality on a countable dense set
of compactly supported continuous functions, minimize the continuous
discrepancy on compact balls, and test one-parameter subgroups at
rational times. The closed subgroup theorem gives a neighborhood of
the identity in \(J(x)\) contained in \(\exp \mathfrak v(x)\).

\paragraph{Recurrence of subspaces.}
For a real split diagonal flow any recurrent subspace under time
one is fixed by the entire flow. Its exterior line converges to
the projectivization of its highest nonzero weight component, a
fixed line. Thus any invariant probability on the Grassmannian
is supported on graded subspaces. By Lemma~\ref{lem:leaf} this
applies to \(\mathfrak v(x)\). In particular \(\mathfrak v\) is
time invariant modulo null sets for each real time.

Give \(U\) the homogeneous radius \(\max_k\norm{u_k}^{1/k}\) in
logarithmic coordinates of grade \(k\). The infimum of this radius
on \(J(x)\setminus\exp\mathfrak v(x)\), if finite, is strictly
positive. It is measurable by compact exhaustion at positive
distance from \(\exp\mathfrak v(x)\), and scales by \(e\) under
time one. Stationarity forces \(J(x)=\exp\mathfrak v(x)\) almost
surely. The logarithm of the translation scalar is a continuous
character there, by testing the measure on a bump of positive
integral. Its differential transforms by the dual of
\(\Delta_{-1}\) under time one. In a graded orthogonal norm it
is multiplied by at most \(e^{-1}\). Stationarity forces
the character to vanish.

As a function of \(\Phi\), the algebra \(\mathfrak v\) is shared.
It is plaque-constant by the invariant-test argument of
\secref{sec:leaf}. At a typical point, for almost every conditional
displacement \(w\), Lemma~\ref{lem:leaf} now gives
\[
       \Ad(w^{-1})\mathfrak v(x)=\mathfrak v(xw)=\mathfrak v(x).
\]
Thus the centered measure is locally supported on the normalizer
of \(B_x=\exp\mathfrak v(x)\) and is left invariant under \(B_x\).
In this normalizer disintegrate over the cosets \(B_x w\). The
conditional measures there are locally Haar up to scale, by
uniqueness in product charts, testing first on a countable dense
family of left translations. Right multiplication by \(b\in B_x\)
on \(B_x w\) is right translation in \(B_x\) by \(wbw^{-1}\).
Unimodularity of the nilpotent group \(B_x\) therefore gives local
right invariance even in the three-step case.

Conditioning on \(\mathfrak v\) preserves the plaque conditionals
by constancy. With the subgroup now fixed, integrate right derivatives
of tests supported inside boxes, sum by a partition of unity and
integrate along flow intervals to obtain global right invariance.
A countable dense family of smooth tests suffices. This argument
persists on further conditioning on the time-invariant sigma
algebra, countably generated modulo null sets and plaque-constant
by the same argument. Thus almost every time-ergodic component has
this right invariance.

\subsection{Excluding a trivial symmetry group}\label{sec:zero}

Suppose the event \(\mathfrak v=0\) has positive probability.
It is invariant and shared. Condition on it, retaining the name
\(\nu\). Stationarity and the log moment persist, as do the lifted
equations and sharing of \(\Phi\) by Lemma~\ref{lem:conditioning}.
The event is constant on almost every conditional fiber, so this
restriction preserves the whole projective label. On a Borel conull
subset of \(X_*\) we now have \(J(x)=\exp\mathfrak v(x)=\{1\}\).
For any two points \(x,xw\) of this subset on a common plaque,
equality of labels implies \(w^{-1}\in J(x)\) by
Lemma~\ref{lem:leaf}, hence \(w=1\).

\paragraph{Names and displacements.}
Choose a countable Borel partition \(\mathcal P\) of finite Shannon entropy
into sets compactly contained in product charts, with logarithmic
displacement diameter at most \(\epsilon_0\) of
Proposition~\ref{prop:segment}. Require that whenever two points
have the same labels at two consecutive times, their next displacement
is the adjoint translate of the preceding one. To arrange this use
the bands \(j\leq\log H<j+1\) and charts of diameter
\(c\exp(-C(j+1))\) as in \secref{sec:coordinates}. The change of
\(\log H\) in one step is bounded, so after conjugation the two
candidate displacements lie within the injectivity radius for small
\(c\) and large \(C\). Use smaller interiors and disjointize. The
number of pieces per band is at most exponential. Comparison with
the distribution \(2^{-j-1}\) gives finite band entropy by the
finite first moment, and the within-band entropy adds at most a
constant times \(1+\int\log H\,d\nu\). Include the charts in the
leaf construction. Write \(Z_j\) for the partition label at time \(j\).

\paragraph{Conditional upper bound.}
Write \(Z_0^j=(Z_0,\ldots,Z_j)\) and \(\Phi_j=\Phi(xa_j)\).
We claim that
\[
                         \Ent(Z_0^n\mid\Phi_0)=o(n).
\]
Take \(z\) to be the transverse coordinate in the box of the
atom \(Z_0\). On the preceding conull Borel set the map
\(x\mapsto(Z_0(x),z(x),\Phi(x))\) is Borel and injective, since
the first two entries specify a plaque. By Lusin--Souslin its image
is Borel and the inverse there is Borel. In particular \(Z_1\) is
determined measurably and
\(\Ent(Z_1\mid Z_0,z,\Phi)=0\). Given \(\eta>0\), choose a finite
transverse grid label \(Q\) in finitely many atoms, constant on
the rest, so that
\[
                       \Ent(Z_1\mid Z_0,\Phi,Q)<\eta .
\]
Indeed use refining grids with null boundaries for the restricted
distributions. Conditional expectations converge on increasing
information. Truncating \(Z_1\) to finitely many symbols costs at most
the entropy in its discarded tail, which tends to zero.

Take a further finite-entropy initial refinement \(\mathcal R\) of
displacement diameter \(\epsilon\), using the same chart construction.
For two points in a common initial refinement atom with common prefix
through \(j\), the time-\(j\) displacement is \(\Ad(a_{-j})\) times
the initial displacement. It is bounded, and every component outside
\(\Lie U\) is \(O(\epsilon)\). Thus in the finitely many selected
boxes the transverse coordinates at time \(j\) differ by
\(O_Q(\epsilon)\). Indeed deleting these small components in the
logarithm moves the displacement to \(U\), and the local quotient
map is smooth on a slightly larger chart.

Choose a representative in each cell of the refinement and prefix.
Predict \(Q\) at time \(j\) by its value on the representative at
that time. An error places the sample near a grid boundary, with
probability tending to zero uniformly in \(j\) by stationarity.
For error probability \(q\), the entropy cost is at most the binary
entropy of \(q\) plus \(q\) times the logarithm of the finite alphabet
size. Choose \(\epsilon\) to make this less than \(\eta\).
Put \(Q_j=Q(xa_j)\). Since \(\Phi_0\) determines \(\Phi_j\),
the chain rule, reduction of entropy by conditioning and stationarity
give
\[
\begin{aligned}
 \Ent(Z_{j+1}\mid\mathcal R,Z_0^j,\Phi_0)
 &\leq \Ent(Q_j\mid\mathcal R,Z_0^j)\\
 &\quad+\Ent(Z_{j+1}\mid Z_j,Q_j,\Phi_j)<2\eta .
\end{aligned}
\]
Consequently
\[
 \Ent(Z_0^n\mid\Phi_0)\leq
      \Ent(\mathcal R)+\Ent(\mathcal P)+2n\eta .
\]
Divide by \(n\), let \(n\to\infty\) for fixed grids and refinement,
then let \(\eta\downarrow0\).

\paragraph{Conditional lower bound.}
By stationarity and the finite first moment of \(\log H\),
\(\sum_{n\geq1}\nu\{H(xa_{n/2})>e^{\beta n}\}<\infty\).
Borel--Cantelli gives a set \(F_*\) of positive measure where
\(H(xa_{n/2})\leq e^{\beta n}\) for every \(n\) beyond a common
threshold. For each name through time \(n\) meeting this set choose
such a point as center. The two endpoint bounds of
Proposition~\ref{prop:segment} hold for the entire name by the
construction of \(\mathcal P\).

By Lemma~\ref{lem:conditioning} the conditional probabilities
\(\nu_\phi\) given \(\Phi=\phi\) have the lifted equations almost
surely. This alone suffices for \eqref{eq:segment}. On one conull
set of labels, every such name has conditional mass at most
\(Ce^{-cn}\), by uniformity and countability over names and times.
Stationarity above was used only for \(\nu\). Writing \(E_n(x)\)
for the name atom gives
\[
\begin{aligned}
 \Ent(Z_0^n\mid\Phi_0)
    &=\int -\log\nu_{\Phi(x)}(E_n(x))\,d\nu(x)\\
    &\geq \nu(F_*)\,(cn-\log C).
\end{aligned}
\]
This contradicts the upper bound. Hence \(\mathfrak v\ne0\) almost surely.
Apply \secref{sec:symmetry} and repeat for reversed time to prove
Proposition~\ref{prop:invariance}.

\section{Excluding proper rational algebraic marks}\label{sec:marks}

\begin{proposition}\label{prop:marks}
Let \(\nu\) satisfy the lifted equations. There is no fixed nontrivial
proper connected real algebraic subgroup \(L\) of \(\GG\), generated
algebraically over \(\C\) by unipotents, such that
\(\Ad(g)\Lie L\) is rational for \(\nu\)-almost every \(\Gamma g\).
\end{proposition}

Here a rational subspace has a basis over \(\Q\) in Chevalley
coordinates. In characteristic zero a connected algebraic subgroup
is determined by its Lie algebra, so a rational Lie space here gives
a rational subgroup by descent.

If the unipotent radical of \(L\) is nontrivial, apply the
characteristic-zero Borel--Tits normalizer construction \cite{BT}.
Start with that radical, take its algebraic normalizer in \(\GG\),
then the unipotent radical of the normalizer, and continue. The
increasing sequence of unipotent groups stabilizes and the final
normalizer is a proper parabolic. The construction commutes with
conjugation and extension of perfect fields of characteristic zero.
It gives a fixed parabolic with rational transport. For a fixed
applicable type there is a unique containing maximal parabolic of
that type, contradicting Proposition~\ref{prop:parabolic}.

The remaining \(L\) is semisimple since unipotents have trivial
image in a torus. We describe its possibilities over \(\C\).
In rank two a maximal torus of \(L\) is maximal in \(\GG\), and the
roots form a symmetric subset closed under root addition. The only
proper spanning possibilities are the six long roots and a perpendicular
long and short pair together with their negatives. Indeed two
independent short directions, or a nonperpendicular long and short
pair, generate all roots under reflections and brackets. The long
roots give \(A_2\).

In rank one the type is \(A_1\). The Lie algebra of the normalizer
is the sum of \(\Lie L\) and its centralizer since every derivation of
a semisimple Lie algebra is inner. The centralizer is reductive by
complete reducibility, with rank at most one. If its rank is one,
the combined torus is maximal and the combined algebra is torus-stable.
Then the \(A_1\) uses a root pair, whose perpendicular pair centralizes
it by the root list. The combined algebra is of type
\(A_1\times A_1\). In rank two there is no positive-dimensional
centralizer. The argument over \(\C\) includes nonsplit rational
forms. In particular one must distinguish the split two-factor real
group from the compact \(\SO(4)\), which contains no nontrivial real
unipotent.

\subsection{The two smaller normalizers}\label{sec:small}

For \(A_1\) and \(A_1\times A_1\), take a positive measure set in
an injective chart of lifts where the transported rational Lie space
is one fixed \(L_0\), possible by countability. All rational returns
between these lifts normalize \(L_0\).

We record the split-prime choice used here and below. The primes
splitting completely in a fixed finite Galois extension have
divergent reciprocal sum even after finitely many omissions. This
follows from Chebotarev or directly from the pole of the Dedekind
zeta function at one. In its logarithm the prime ideals of residue
degree greater than one contribute a bounded amount as the real
argument decreases to one. The degree-one unramified primes lie
over completely split primes.

Take such an extension over which the identity component of the
normalizer splits, with a split maximal torus, a containing maximal
torus of \(\GG\), a conjugator taking the latter to the standard
torus, and representatives for all components. These choices exist
over the algebraic closure by reductive group structure. Discard
finitely many primes so that the fixed conjugators and component
representatives are integral with integral inverses at the selected
places. The integral compact of the split identity component is in
\(K_p\) there. Indeed one can spread out its split model, root
parametrizations and embedding over the ring of integers with
finitely many primes inverted. Cartan decomposition within the
identity component thus bounds the number of image vertices by the
sum of its own Cartan degrees, with a fixed factor for components.

For an ambient shape \((a,b)\) only cocharacters conjugate into
\(W(a,b)\) contribute. There are boundedly many. For each, the Cartan
degree in a split group is \(O(p^d)\), where \(d\) is the sum of the
positive root evaluations in dominant order, by root subgroup
indices. For \(A_1\) the root is a weight in the ambient adjoint
action, of absolute evaluation at most \(3a+2b\). For the two factors
the perpendicular pairs give at most \(4a+2b\) in total. The
corresponding comparison, including the remaining case, is
\[
\begin{array}{ccc}
\toprule
 \text{Connected normalizer}&
      \text{Degree exponent}&\text{After normalization}\\
\midrule
 A_1 &3a+2b&-2a-b\\
 A_1\times A_1&4a+2b&-a-b\\
 A_2\ \text{(long)}&6a+4b&a+b\\
\bottomrule
\end{array}
\]
The first two rows save at least \(p^{-1}\) on every nonzero
shape. Distinct primes give independent vertex choices, hence
\(O(1/(pq))\) per pair. At a repeated prime the spherical expansion
gives \(O(1)\), including the zero shape. Taking arbitrarily many
arbitrarily large split primes in \eqref{eq:prime-sum} contradicts
positive mass, including for diagonal and principal rank-one
embeddings. In the last row the problem of many returns
(cf.\ \cite{STS}) appears as \(a+b>0\) for every nonzero shape.

\subsection{The long-root subgroup and compressed kernels}\label{sec:compression}

In the seven-dimensional representation the weights are the six
short roots and zero, with multiplicity one. The long-root \(A_2\)
fixes precisely the zero weight line, nonisotropic for the invariant
rational quadratic form by the nondegenerate pairing of opposite
weights. The entire algebraic stabilizer of a nonzero vector on this
line is \(\SL_3\). Indeed use the trace-zero part of the split
octonions and rescale the vector over the algebraic closure to
satisfy \(v^2=1\). An automorphism fixing \(v\) fixes the two
complementary idempotents \((1\pm v)/2\). In the split Zorn matrix
model the pairing then forces the off-diagonal three-spaces to
transform by a matrix and its inverse transpose. The cross products
force determinant one. Conversely these transformations preserve the
product. This also realizes the integral long-root \(\SL_3\) with
the standard torus.

The transported vector line is rational by the common kernel
equations of the transported Lie algebra. Fix a real generator and
condition on the square class in \(\Q^\times/(\Q^\times)^2\) of the
quadratic value of a rational generator of the transported line.
This countable label is shared by rational invariance of the form.
On a conditional probability as in Lemma~\ref{lem:conditioning},
a single real rescaling makes \(gv\) rational almost surely. Indeed
a fixed rational value in that class determines the generator up to
sign.

Take the vector-marked section \(f\) of \secref{sec:equations}.
Fix a rational vector \(v_0\) attained on a positive mass chart of
lifts. Choose a set \(\mathcal P_*\) of split primes with divergent
reciprocal sum as in \secref{sec:small}, such that \(v_0\) is
\(K_p\)-conjugate to a multiple of the standard vector and its
stabilizer integrally conjugate to the standard \(\SL_3\). Take
the field of definition of a conjugator and scalar over the
algebraic closure, pass to a Galois extension and omit bad primes.

Call a vector mark good at \(p\in\mathcal P_*\) if it belongs locally
to \(K_pv_0\), independently of the integral lift. Let \(E\) be the
set of marks good at every selected prime. The chart gives
\(\norm{\one_E f}^2=m_0>0\). At a fixed \(p\) restrict to the part
good at all other selected primes. This subspace reduces the
\(p\)-Hecke sums since the steps are integral units elsewhere. On
this subspace denote the restricted section again by \(f\), and put
\[
      P_0=\one_E,\qquad f=f_0+f_+,\qquad f_0=P_0 f,\qquad
      \norm{f_0}^2=m_0.
\]
The possible supports of \(f_+\) for different \(p\) are disjoint,
each allowing failure at exactly that prime.

\paragraph{Transport at good vertices.}
At the chosen prime use the integral conjugation above to
identify the stabilizer of \(v_0\) with \(H_3=\SL_3(F)\), and put
\(K_3=H_3\cap K_p=\SL_3(\OO)\), \(\Lambda_0=\OO^3\).
Write a good mark at a lift \(g\) as \(kv_0\), \(k\in K_p\).
Record an incidence by
\[
 [k,M],\qquad M\subset\Lambda_0,\quad [\Lambda_0:M]=p,\qquad
 (k,M)\sim(ku,u^{-1}M)\quad(u\in K_3).
\]
Give this finite fiber counting measure. An integral change
\(g\mapsto\gamma g\) sends the frame \(k\) to \(\gamma k\).
These data are Borel, for example by choosing a Borel section
of the compact quotient \(K_p/K_3\).

A step \(sK_p\) has good endpoint precisely when
\(s^{-1}kv_0\in K_p v_0\), or \(s=khk'\) with \(h\in H_3\),
\(k'\in K_p\). Thus good vertices correspond to \(hK_3\), and the
new frame is \((k')^{-1}\). A second good step in this frame with
relative vertex \(h_2K_3\) gives \(hh_2K_3\) in the original frame.
Right \(K_3\) ambiguity just permutes each spherical list.
Using rational representatives from \secref{sec:coordinates}
and transport from \secref{sec:equations}, these lists therefore
multiply by \(H_3\)-convolution. Reversal inverts relative position,
giving the adjoints and absolute degree bounds on sections. Each
compression to \(E\) is restriction of the ambient kernel to \(H_3\)
with \(\vol(K_3)=1\). Restriction is linear. To retain paths that
leave and reenter \(E\) we take powers in the ambient algebra first.

Write \(H_{xy}\) for the normalized \(\SL_3\) sum of fundamental
coweight coordinates \((x,y)\), \(x\equiv y\pmod 3\), with weight
\(p^{-x-y}\). Take the long simple roots \(\beta,3\alpha+\beta\).
Restriction is
\[
 C(a,b)\big|_{H_3}=r^{2a+b}\sum_{(x,y)\in\mathcal I_{a,b}} H_{xy},
 \qquad
 \mathcal I_{a,b}=\{(b,3a+b),(3a+b,b)\},
\]
with a repeated pair counted once. The long Weyl group has index two
and the difference of normalization exponents is
\((5a+3b)-(3a+2b)\). In particular \(A=P_0 T P_0=rH_{11}\) on \(E\).
The amplifier in \cite{Pitale} concerns a family of lifts. Here
we need a bound uniform in the eigencharacter of the lifted
equations. We first use incidence to bound \(A\) from below.

\begin{lemma}\label{lem:incidence}
Let \(R\) pull sections on \(E\) back to the incidence cover.
Let \(S\) sum, with transport back to the source, over the
index-\(p\) superlattices of the recorded \(M\), including the
source lattice. With \(d_p=p^2+p+1\),
\[
 S^*=S,\qquad S^2=d_p S,\qquad R^* S R=d_p I+p^2 H_{11}\geq0 .
\]
The unnormalized degree of \(H_{11}\) is \(d_p(d_p-1)\).
\end{lemma}
\begin{proof}
Vertices \(hK_3\) are lattices \(h\Lambda_0\) of determinant
valuation zero. An index-\(p\) sublattice of \(\Lambda_0\) is given
by a plane modulo \(p\), and an index-\(p\) superlattice of \(M\)
by a line in \(p^{-1}M/M\). Each count is \(d_p\), and every such
superlattice has determinant valuation zero. For a rational step
\(s=khk'\) through \(M\), so \(M\subset h\Lambda_0\), use
\[
 [k,M]\longmapsto[(k')^{-1},h^{-1}M],\qquad
 g\longmapsto s^{-1}g .
\]
Indeed \([\Lambda_0:h^{-1}M]=[h\Lambda_0:M]=p\).
Replacing \(k\) by \(ku\) replaces \((M,h)\) by
\((u^{-1}M,u^{-1}h)\) and leaves the target unchanged. Replacing
\(h\) by \(hu\) replaces \(k'\) by \(u^{-1}k'\), precisely the
allowed equivalence at the target. Changing the initial lift by
\(\gamma\) changes \(s\) to \(\gamma s\) and gives the same endpoint.

For a second step \(t=(k')^{-1}h_2 k''\) the recorded lattice
becomes \((hh_2)^{-1}M\) and the pullback is
\(L_{s^{-1}}L_{t^{-1}}=L_{(st)^{-1}}\).
Products giving the same final lattice give the same local vertex.
Their rational representatives differ on the right by an element
of \(\Gamma\) by integrality at every finite place. Explicitly,
\(s\mapsto s\gamma\) changes the endpoint to
\[
       \bigl(\gamma^{-1}s^{-1}g,\,
              [\gamma^{-1}(k')^{-1},h^{-1}M]\bigr).
\]
This is exactly an integral change of lift on the cover. Thus all
such paths give the same pullback, including the identity pullback
on closed paths.

Reversal uses \(h^{-1}\) and recovers the source incidence.
The row and column counts are \(d_p\). By \secref{sec:equations}
the sum is bounded and reversal gives \(S^*=S\). For each final
choice the intermediate lattice may be any of the \(d_p\)
superlattices of \(M\), since
transport in its frame records exactly that same \(M\). Each
choice has the same pullback. Hence \(S^2=d_p S\) and \(S/d_p\) is an
orthogonal projection. The counting adjoint \(R^*\) gives \(d_p\)
diagonal terms. Distinct lattices through \(M\) intersect in \(M\)
and determine it uniquely. Conversely intersection of index \(p\)
in both means relative elementary exponents \((-1,0,1)\), exactly
type \((1,1)\). Thus the off-diagonal sum is \(p^2H_{11}\), of
degree \(d_p(d_p-1)\), proving the identity and positivity.
\end{proof}

\subsection{The second and fourth moments}\label{sec:moments}

Put \(M_j=P_0T^jP_0\) on \(E\), so \(M_0=I\), \(M_1=A\).
These commute by the restriction formula. In particular
\(M_2-A^2=P_0T(I-P_0)TP_0\) measures the excursions lost by
powering the compression. For \(k=1,2\) define
maps from sections on \(E\) to the larger restricted space by
\[
 W_k u=\sum_{j=0}^k\binom{k}{j}(-1)^{k-j}T^j A^{k-j}u ,
\]
applying \(A\)-powers before extension by zero. Then \(P_0W_1=0\)
and direct multiplication gives
\[
\begin{aligned}
 V&=W_1^*W_1=P_0 W_2=M_2-A^2,\\
 B&=W_2^*W_2=M_4-4AM_3+6A^2M_2-3A^4 .
\end{aligned}
\]
We shall use the following identities and norm bounds.
\begin{equation}\label{eq:moments}
\begin{aligned}
 V   &=(1+r)(1-r^3)I+(1-r)A,\\
 B   &=2r^2H_{22}+E_1, & \norm{E_1}&\leq Cp,\\
 A^2 &=r^2H_{22}+E_2,  & \norm{E_2}&\leq Cp .
\end{aligned}
\end{equation}

\paragraph{Finite calculation.}
For \(B\) the support and lowest powers of \(r\) in the normalized
\(H\)-basis are
\[
\begin{array}{c|ccccc}
 (x,y)&(0,0)&(1,1)&(0,3),(3,0)&(2,2)&(1,4),(4,1)\\ \hline
 \text{Lowest power}&0&1&2&2&4
\end{array}
\]
The coefficient of \(r^2H_{22}\) is two. For the square in the
smaller algebra one obtains
\[
\begin{aligned}
 H_{11}^2={}&H_{22}+(1+r)(H_{30}+H_{03})\\
            &+(2+r-r^2)H_{11}+(1+2r+2r^2+r^3)I .
\end{aligned}
\]
To obtain the table use \eqref{eq:alternant} for both root data.
For \(0\leq j\leq4\) expand \((S_1+1-r^3)^j\) in the ambient
polynomials by successively subtracting the highest dominant monomial
coefficient times its polynomial. Replace each index by the restriction
in \secref{sec:compression} using the second datum. This gives the
\(M_j\). Perform the binomial subtractions for \(V,B\) there, again
removing highest terms. The program \texttt{verify.py} implements
these integer Laurent divisions and checks reconstruction at each
change of basis.

The operator cost of \(r^kH_{xy}\) is \(O(p^{x+y-k})\) by degree.
In \(B\) the only term of possible cost \(p^2\) is \(2r^2H_{22}\).
In \(A^2=r^2H_{11}^2\) it is \(r^2H_{22}\). This proves
\eqref{eq:moments} and in particular
\(\norm{B-2A^2}\leq Cp\).

\paragraph{A lower bound from incidence.}
Lemma~\ref{lem:incidence} gives \(H_{11}\geq-p^{-2}d_p I\).
Since \(A=rH_{11}\), positivity and the absolute degree bound give
\[
 -r(1+r+r^2)I\leq A\leq p^{-3}d_p(d_p-1)I\leq CpI .
\]
Substitution in \eqref{eq:moments} yields
\[
 V\geq\bigl((1+r)(1-r^3)-(1-r)r(1+r+r^2)\bigr)I
       =(1-r^3)I\geq\tfrac12 I .
\]
Also \(\norm{V}\leq Cp\). For nonnegative spectral values \(a\) of \(A\) one has
\(a^2\leq Cp a\), and on the negative spectrum
\(|a|\leq r(1+r+r^2)\). Functional calculus therefore gives
\(A^2\ll pV\). Combining \(\norm{B-2A^2}\leq Cp\) with the
separate positivity \(B=W_2^*W_2\) gives \(0\leq B\ll pV\),
as quadratic forms with absolute constants.

\paragraph{Mass outside the good set.}
On the restricted space \(Tf=tf\), and \(t\) is real. Since
\(P_0W_1=0\), the adjoint equation and the second pairing give
\[
      W_1^* f_+=(t-A)f_0,\qquad
      \ip{W_2 f_0}{f}=\norm{(t-A)f_0}^2 .
\]
Put \(v=\ip{Vf_0}{f_0}\geq m_0/2\). Split the last pairing at \(E\).
The part against \(f_0\) equals \(v\), and
\(\norm{W_1}^2=\norm{V}\), \(\norm{W_2f_0}^2\leq Cp v\).
Consequently
\[
                   v\leq Cp\norm{f_+}^2+
                                      (Cp v)^{1/2}\norm{f_+}.
\]
With \(z=(Cp/v)^{1/2}\norm{f_+}\) this gives \(1\leq z^2+z\),
so \(\norm{f_+}^2\gg m_0/p\). For each prime this is a lower
bound on the original mass failing exactly that test. Those sets
are disjoint, while \(\sum_{p\in\mathcal P_*}p^{-1}=\infty\).
This contradicts the original unit norm and proves
Proposition~\ref{prop:marks}.

\section{Stabilizers, shearing and rationality}\label{sec:stabilizers}

We return to the ordered frame limit \(\mu\) of
Proposition~\ref{prop:packets}. A proper stabilizer will supply
the mark excluded by Proposition~\ref{prop:marks}.

\subsection{The stabilizer as a shared label}\label{sec:labels}

Let \(\eta_x\) be the ergodic probabilities for the chosen real
flow in \(\mu\). Denote the Lie algebra of the right stabilizer of
a probability \(\eta\) by \(\hh(\eta)\). This is measurable in
\(\eta\), using the closed subgroup theorem and countably many
compactly supported tests at rational times.

\begin{lemma}\label{lem:stabilizer}
The label \(x\mapsto\hh(\eta_x)\) is shared.
\end{lemma}
\begin{proof}
On a finite cover the normalized counting lift of a time-ergodic
probability has only finitely many ergodic components. Indeed each
invariant set has almost surely constant fiber cardinality, hence
mass an integral multiple of the reciprocal degree. The invariant
sigma algebra is therefore finite modulo null sets. Each component
projects to the original probability by absolute continuity and
ergodicity.

Its stabilizer Lie algebra equals that of the original probability.
The original algebra is graded by time. Its zero-weight flows preserve
the counting lift, commute with time and act trivially on the finite
invariant algebra by continuity. For a nonzero-weight flow the
indicator of any component is invariant under it. In the unitary
representation on the lifted probability, conjugate that flow
toward the contracting time direction and use time invariance of
the indicator and continuity at the identity. The reverse inclusion
of stabilizer algebras follows by projection.

Now disintegrate the two counting lifts on a rational cover first
over the respective time components. On the common part the time
averages of the same countable family of compactly supported continuous
tests on the cover identify the same component by the pointwise
ergodic theorem. Its stabilizer algebra gives the label on each
side, proving sharing.
\end{proof}

Condition \(\mu\) on this label. Write \(\nu\) for a resulting
probability with fixed algebra \(\hh\), \(\eta\) for one of its
original time-ergodic components and \(\theta\) for an ergodic
component of \(\eta\) under a connected subgroup preserving \(\eta\)
and normalized by time. These statements concern almost every
component at each step. The lifted equations pass to \(\nu\) by
Lemma~\ref{lem:conditioning}. Since \(\hh(\eta)=\hh\) almost surely,
the flows generated by \(\hh\) preserve the integral \(\nu\).
By Proposition~\ref{prop:invariance}, \(\hh\) contains \(D\) and
meets both positive and negative grades.

For any such subgroup the stabilizers satisfy
\[
                          \hh(\theta)\subseteq\hh(\eta).
\]
Indeed time permutes the subgroup components equivariantly by
uniqueness of ergodic decomposition. Their stabilizer subspaces
have invariant distribution under the adjoint time action, so
\secref{sec:symmetry} makes them fixed by the whole flow.
Thus the subspace label is constant by time ergodicity of \(\eta\),
and its flows preserve the integral \(\eta\). We use ergodic
decomposition for continuous actions of second countable locally
compact groups on standard probability spaces. Equivariance modulo
null sets for each fixed time suffices.

Suppose \(\hh\) is proper. Fix a nonzero \(E\in\hh\) of nonzero
time weight and set \(U_0=\exp(\R E)\). Bracketing by \(E\)
strictly shifts grades in one direction. The two grade ranges are
\([-3,3]\) and \([-2,2]\), so \((\ad E)^7=0\). In particular
\(U_0\) is Ad-unipotent and normalized by time. We keep this
same direction for the rationality argument in either case.

\subsection{Shearing in the semisimple case}\label{sec:shear}

Let \(\ssalg\) be the Lie subalgebra generated by the real
elements of \(\hh\) acting nilpotently under \(\ad\) on \(\g\).
It contains \(E\) and is an ideal of \(\hh\), since the connected
group of \(\hh\) preserves the generating set.

\paragraph{Products of connected subgroups.}
The algebra \(\ssalg\) is algebraic. Its one-parameter unipotent
generators are algebraic, and over \(\C\) a subgroup generated by
connected algebraic subgroups is algebraic with Lie algebra generated
by theirs. To recall the proof, maximize the dimension of the closure
of a finite product of the subgroups. This closure is irreducible
and stable under multiplication on either side by each generator,
by maximality of the dimension. The product contains an open dense
subset of the closure by constructibility, so products with inverses
cover it. In characteristic zero the differential of the product
has generic rank equal to that dimension. Its translated image is
spanned by conjugates of the generating Lie spaces and hence belongs
to the Lie algebra they generate, which is stable under each
connected generator. This proves the Lie assertion.
Complex conjugation gives descent here.

Suppose first that the algebraic group with Lie algebra \(\ssalg\) is reductive. It is semisimple with
no compact simple factor since its generating unipotents project
trivially to tori and compact factors. Write \(S\) for its connected
real group and \(C\) for its Lie centralizer. Complete reducibility
gives an \(S\)-stable decomposition
\[
                \g=\ssalg\oplus C\oplus M,\qquad M^S=0 .
\]
Let \(L\) be the algebraic normalizer of \(\ssalg\). Its Lie algebra
is \(\ssalg+C\), containing \(\hh\). It is proper since
\(\ssalg\) is a nonzero proper subalgebra and \(\g\) is simple.
For a time component
\(\eta\) with this label take an \(S\)-ergodic component \(\theta\)
as in \secref{sec:labels}. We show that \(\theta\) is carried by a
single \(L\)-orbit.

\paragraph{Ergodic unipotent directions.}
Choose \(E_*\in\ssalg\) nilpotent and nonzero in every simple factor,
by adding one such element in each. Such elements exist by the
generating property. Finitely many \(S\)-conjugates \(E_i\) span
\(\ssalg\), since their total span is an ideal projecting nontrivially
to each factor. Every \(u_i(t)=\exp(tE_i)\) acts ergodically on
\(\theta\). To see this, put \(E_*\) into a real \(\mathfrak{sl}_2\)
triple in each factor by Jacobson--Morozov and use the diagonal copy.
In a continuous unitary representation an upper unipotent fixed
vector is fixed by the positive diagonal. In the elementary matrix
notation of \secref{sec:oscillator} use, for \(r>0\),
\[
 u\bigl((r-1)/\epsilon\bigr)l(\epsilon)
 u\bigl((r^{-1}-1)/\epsilon\bigr)
           =\begin{pmatrix}r&0\\ \epsilon&r^{-1}\end{pmatrix}.
\]
Continuity at the lower element proves the assertion as
\(\epsilon\to0\). Contraction gives invariance under all nonzero
weights of this diagonal in \(\ssalg\). They generate an ideal,
since the zero weight normalizes them. The ideal meets each simple
factor and is all of \(\ssalg\). Apply this to invariant indicators
and conjugate.

\paragraph{Comparison of nearby points.}
On a set \(E_0\) of measure arbitrarily close to one the averages
along \(u_i(Rt)\) of compactly supported continuous tests converge
uniformly in the initial point to the \(\theta\)-integral as
\(R\to\infty\), for each fixed bounded interval of \(t\) of positive
length. Use the pointwise ergodic theorem and Egorov's theorem for
rational intervals and countably many dense tests with summably
small exceptional measures, then approximate.

Suppose no single \(L\)-orbit has positive mass. These orbits are
Borel by compact exhaustion and a positive mass orbit would be
conull by \(S\)-ergodicity. For a small relatively compact open
ball \(B_0\) in \(S\) with null boundary, Fubini gives a positive
measure set of \(x\) with
\(xr\in E_0\) for more than nine tenths of \(r\in B_0\) in Haar
measure. Take \(x\) in this set and in the support of its restriction.
Choose \(x_j\) in the set tending to \(x\) outside \(xL\). Locally
write
\[
        x_j=x s_j c_j\exp(V_j),\qquad
        s_j\in S,\quad c_j\in\exp C,\quad 0\ne V_j\in M ,
\]
with group factors tending to the identity and \(V_j\to0\).
By overlap of small translates of \(B_0\), choose \(r_j\in B_0\)
with \(x s_j r_j,x_j r_j\in E_0\). The discrepancy is
\(c_j\exp(V'_j)\), where \(V'_j=\Ad(r_j^{-1})V_j\in M\).
For a fixed \(i\) along a subsequence,
\[
                         P_j(t)=\Ad(u_i(-t))V'_j
\]
is nonconstant, since the common fixed space in \(M\) vanishes.
These are bounded-degree polynomials with coefficients tending to
zero. Choose \(R_j\to\infty\) so the largest norm of a nonconstant
coefficient in \(P_j(R_j t)\) is one. A subsequence converges to a
nonzero \(M\)-valued polynomial \(P\) with \(P(0)=0\).

After the shifts \(u_i(R_jt)\) the discrepancy converges uniformly
on compact intervals to \(\exp(P(t))\), since \(c_j\) centralizes
\(S\). Average a compactly supported continuous test along the two
points on a fixed interval \(I\). Subdivide and freeze the limiting
discrepancy on each subinterval. Continuity of right translation in
the uniform norm bounds the error by a quantity tending to zero with
the mesh. The uniform ergodic limits therefore give
\[
           \int f\,d\theta=\frac1{|I|}\int_I\int
                   f(y\exp(P(t)))\,d\theta(y)\,dt .
\]
Shrinking the intervals gives invariance for every \(t\). Near zero
the logarithms \(P(t)\) then belong to \(\hh(\theta)\subset\ssalg+C\).
This contradicts \(P(t)\in M\) and \(P\ne0\). Thus a single
\(L\)-orbit carries \(\theta\).

\subsection{The nonreductive case}\label{sec:ratner}

Suppose that the algebraic group with Lie algebra \(\ssalg\) has
nontrivial unipotent radical. Here we invoke Ratner's published
1991 measure-classification theorem for a one-parameter
Ad-unipotent flow \cite{Rat}. The invariant complement used in
\secref{sec:shear} need not exist in this case.

Use \(U_0\) fixed in \secref{sec:labels}. For almost every
\(U_0\)-ergodic component \(\theta\) of \(\eta\), the stabilizer
inclusion there gives \(\hh(\theta)\subseteq\hh\).

The ambient group is the connected split real group \(G_2(\R)\),
\(\Gamma\) is a lattice by \secref{sec:coordinates}, \(U_0\) is
Ad-unipotent, and \(\theta\) is a \(U_0\)-invariant ergodic probability.
Ratner's theorem gives a homogeneous probability carried by a single
orbit of a connected subgroup containing \(U_0\) and preserving
\(\theta\). Indeed if the orbit group is disconnected, its countably
many identity-component orbits are Borel by compact exhaustion and
\(U_0\)-invariant, so ergodicity selects one. The connected group's
Lie algebra lies in \(\hh(\theta)\subseteq\hh\).
It follows by connectedness that this subgroup lies in the algebraic
normalizer
\[
                     L=\{g\in G:\Ad(g)\hh=\hh\}.
\]
Indeed \(\exp(\hh)\) normalizes \(\hh\). Thus \(\theta\) is carried
by a single \(L\)-orbit. This normalizer is proper since a nonzero
proper subalgebra of the simple Lie algebra \(\g\) cannot be an
ideal.

\subsection{Extracting a shared rational mark}\label{sec:hull}

With \(\hh\) fixed, both branches give a fixed proper real
algebraic group \(L\). Almost every \(\theta\) is \(U_0\)-invariant
and carried by one \(L\)-orbit, since in \secref{sec:shear} we have
\(E\in\ssalg\) and \(U_0\subset S\). The orbit may vary with
\(\theta\). We descend to a statement on \(\nu\) by countability.

\paragraph{Recurrence of polynomial spaces.}
For such an orbit \(\Gamma gL\) put \(L'=gLg^{-1}\) and
\(\Lambda=\Gamma\cap L'\). Use the Borel parametrization
\(\Lambda\backslash L'\to\Gamma g L\), \(b\mapsto\Gamma b g\),
with measurable inverse by compact exhaustion of injective charts.
In degree at most \(m\) the space \(I_m\) of polynomials in matrix
entries vanishing on \(\Lambda\) is rational by integer evaluation.
The space of polynomials vanishing on \(\Lambda b\) is a translate
of \(I_m\) and depends continuously on the orbit parameter in this
model. Right multiplication by \(gU_0g^{-1}\) acts on these
subspaces through a unipotent linear action on polynomials.

By recurrence, almost every such subspace is fixed by this flow.
Indeed the exterior line has a polynomial orbit. The leading
coefficient line is fixed and is its only possible projective limit
at positive infinity. Apply this simultaneously for all \(m\).
The polynomials vanishing on \(\Lambda b\) then vanish at
\(b g U_0 g^{-1}\). Translating back, the common zero set of all
\(I_m\) contains
\[
                          b g U_0 g^{-1}b^{-1}.
\]
Inside the algebraic group this zero set is the rational Zariski
closure of \(\Lambda\), contained in \(L'\) and hence proper.
The existence of such a proper rational group is a countable
Borel alternative, since rational algebraic subgroups are countable
and containment of the exponential line can be tested at rational
times. Integrating gives, for \(\nu\)-almost every
\(\Gamma g'\), a proper rational algebraic subgroup containing
\(\exp(\R\Ad(g')E)\).

\paragraph{The smallest rational Lie space.}
The complex Lie algebra of the smallest rational algebraic subgroup
containing this exponential line is generated by the images of
\(\Ad(g')E\) under all automorphisms of \(\C\) over \(\Q\).
Indeed these images are nilpotent. The connected subgroup argument of
\secref{sec:shear} gives a connected algebraic group generated by
the associated unipotent lines. The Lie space descends by invariance
of its Pl\"ucker coordinates in projective space, since the fixed
field is \(\Q\) by extension of embeddings of algebraic numbers and
changes of transcendence basis. Conversely each rational Lie
subalgebra containing \(\Ad(g')E\) contains all the conjugates after
complexification. Thus one can equivalently intersect all rational
Lie subalgebras containing \(\Ad(g')E\) and complexify. This countable
description gives measurability. Denote the resulting rational Lie
space, extended to \(\R\), by \(\llie(g')\).

The label \(\Ad(g'^{-1})\llie(g')\) descends to \(X\) and is shared.
In fact it is unchanged by every rational left translation by
rational equivariance of the construction. Condition on this label
using Lemma~\ref{lem:conditioning}. We obtain a fixed nonzero proper
real algebraic Lie space generated over \(\C\) by unipotent lines,
with rational transport almost surely. This contradicts
Proposition~\ref{prop:marks}. The Hecke equations were used on
conditional probabilities given shared labels. No such equations
were assumed for \(\theta\) or \(\eta\).

\section{Conclusion}\label{sec:conclusion}

Almost every time component of \(\mu\) has full stabilizer Lie
algebra. The split real group is connected by Iwasawa decomposition
with compact group \(\SO(4)\), so uniqueness of invariant probability
gives \(\mu=m\). One available wall flow sufficed in the open
chamber, and the argument applies on either singular ray.

By Proposition~\ref{prop:packets} every subsequence with limiting
joint direction has tight ordered frame probabilities and only
this limit. An arbitrary subsequence has a further extraction
with limiting direction by the joint symbol calculation. Spatial
tightness and the projection assertion therefore give convergence
on \(Y\) for every bounded continuous test. In the notation of
\secref{sec:intro},
\[
                               \lambda=c=1 .
\]

\paragraph{Finite computations.}
The accompanying \texttt{verify.py} checks the two kernel identities
independently of Satake inversion. In the upper Iwahori module with
right \(K_p\)-invariance it starts at the spherical idempotent and
applies each spherical coefficient before the translation by
\(-kd_i\) with factor \(q^{-kD_i/2}\), \(q=p\) formal. Both
residuals vanish in integer Laurent arithmetic. Reversing the
half-power leaves \(149\) and \(57\) nonzero vertex-exponent pairs
for \(\alpha,\beta\), respectively. At \(-6d_i\) the respective
coefficients are \(q^{30}-q^{20}\) and \(q^{18}-q^{12}\).
The program also checks the root data, sextics, Hecke square,
shift exponents and compressed moments. The sample normalizations,
Gaussian examples and occupancy grid are finite tests. The analytic
estimates and dynamical arguments rely on the proofs above.

\section*{AI disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.


\begin{thebibliography}{99}

\bibitem{ART}
J.-P.~Anker, B.~R\'emy and B.~Trojan,
Construction of Brooks--Lindenstrauss kernels on affine buildings of arbitrary reduced type, with applications,
\emph{Math. Ann.} \textbf{396} (2026), art.~55,
\href{https://doi.org/10.1007/s00208-026-03551-0}{\texttt{doi:10.1007/s00208-026-03551-0}},
\href{https://arxiv.org/abs/2312.06860}{\texttt{arXiv:2312.06860}}.

\bibitem{BT}
A.~Borel and J.~Tits,
\'El\'ements unipotents et sous-groupes paraboliques de groupes
r\'eductifs. I,
\emph{Invent. Math.} \textbf{12} (1971), 95--104.

\bibitem{dFST}
A.~de Faveri and Z.~Shem-Tov,
Non-escape of mass for arithmetic quantum limits on hyperbolic 4-manifolds,
2024, \href{https://arxiv.org/abs/2405.04221}{\texttt{arXiv:2405.04221}}.

\bibitem{EL}
M.~Einsiedler and E.~Lindenstrauss,
Diagonal actions on locally homogeneous spaces,
in \emph{Homogeneous Flows, Moduli Spaces and Arithmetic},
Clay Math. Proc. \textbf{10}, Amer. Math. Soc., Providence, RI,
2010, 155--241.

\bibitem{FM}
T.~Finis and J.~Matz,
On the asymptotics of Hecke operators for reductive groups,
\emph{Math. Ann.} \textbf{380} (2021), 1037--1104,
\href{https://doi.org/10.1007/s00208-021-02163-0}{\texttt{doi:10.1007/s00208-021-02163-0}}.

\bibitem{KR}
B.~Kostant and S.~Rallis,
Orbits and representations associated with symmetric spaces,
\emph{Amer. J. Math.} \textbf{93} (1971), 753--809.

\bibitem{Lin}
E.~Lindenstrauss,
Invariant measures and arithmetic quantum unique ergodicity,
\emph{Ann. of Math.} (2) \textbf{163} (2006), 165--219.

\bibitem{Mac}
I.~G. Macdonald,
\emph{Spherical Functions on a Group of \(p\)-adic Type},
Publ. Ramanujan Inst. \textbf{2}, University of Madras, Madras, 1971.

\bibitem{PW3}
Q.~Peng and P.~Wu,
Arithmetic quantum unique ergodicity on the full-level split
\(\SL(3)\) quotient,
companion manuscript and code (software), January 1, 2027,
\href{https://doi.org/10.5281/zenodo.25864054}{\texttt{doi:10.5281/zenodo.25864054}}.

\bibitem{PWtypes}
Q.~Peng and P.~Wu,
Arithmetic quantum unique ergodicity on congruence quotients of
\(\SL_3(\R)\) for arbitrary \(\SO(3)\) types,
companion preprint (fixed quotient and compact type), January 1, 2027,
\href{https://doi.org/10.5281/zenodo.25865611}{\texttt{doi:10.5281/zenodo.25865611}}.

\bibitem{PWd}
Q.~Peng and P.~Wu,
Arithmetic quantum unique ergodicity on split \(\SL_d\) quotients
for \(d=4,5\) and prime dimensions,
companion preprint (full mass for \(4,5\), a possible surviving
factor \(\lambda\) for primes \(d\geq7\)), January 1, 2027,
\href{https://doi.org/10.5281/zenodo.25865460}{\texttt{doi:10.5281/zenodo.25865460}}.

\bibitem{PWSp}
Q.~Peng and P.~Wu,
Arithmetic quantum unique ergodicity for spherical Hecke--Maass
cusp forms on \(\mathrm{Sp}_4(\Z)\),
companion preprint, January 1, 2027,
\href{https://doi.org/10.5281/zenodo.25865540}{\texttt{doi:10.5281/zenodo.25865540}}.

\bibitem{PWHaar}
Q.~Peng and P.~Wu,
A three-quarters Haar bound for non-Hecke quantum limits on division
algebra quotients of \(\SL(3,\R)\),
companion preprint, January 1, 2027,
\href{https://doi.org/10.5281/zenodo.25859875}{\texttt{doi:10.5281/zenodo.25859875}}.

\bibitem{Pitale}
A.~de Faveri and Z.~Shem-Tov,
Mass equidistribution for lifts on hyperbolic 4-manifolds,
2026, \href{https://arxiv.org/abs/2603.01817}{\texttt{arXiv:2603.01817}}.

\bibitem{Prasad}
A.~Prasad,
An easy proof of the Stone--von Neumann--Mackey theorem,
\emph{Expositiones Math.} \textbf{29} (2011), 110--118,
\href{https://doi.org/10.1016/j.exmath.2010.06.001}{\texttt{doi:10.1016/j.exmath.2010.06.001}}.

\bibitem{Rat}
M.~Ratner,
On Raghunathan's measure conjecture,
\emph{Ann. of Math.} (2) \textbf{134} (1991), 545--607.

\bibitem{Satake}
I.~Satake,
Theory of spherical functions on reductive algebraic groups over
\(p\)-adic fields,
\emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{18} (1963), 5--69.

\bibitem{ST}
Z.~Shem-Tov,
Positive entropy using Hecke operators at a single place,
\emph{Int. Math. Res. Not. IMRN} 2022, no.~7, 5071--5107,
\href{https://doi.org/10.1093/imrn/rnaa235}{\texttt{doi:10.1093/imrn/rnaa235}}.

\bibitem{STS}
Z.~Shem-Tov and L.~Silberman,
Arithmetic quantum unique ergodicity for products of hyperbolic 2- and 3-spaces,
\emph{J. Anal. Math.} \textbf{158} (2026), 413--448,
\href{https://doi.org/10.1007/s11854-025-0430-z}{\texttt{doi:10.1007/s11854-025-0430-z}},
\href{https://arxiv.org/abs/2206.05955}{\texttt{arXiv:2206.05955}}.

\bibitem{Sil}
L.~Silberman,
Quantum unique ergodicity on locally symmetric spaces: the degenerate lift,
\emph{Canad. Math. Bull.} \textbf{58} (2015), no.~3, 632--650,
\href{https://arxiv.org/abs/1104.0074}{\texttt{arXiv:1104.0074}}.

\bibitem{SV07}
L.~Silberman and A.~Venkatesh,
On quantum unique ergodicity for locally symmetric spaces,
\emph{Geom. Funct. Anal.} \textbf{17} (2007), 960--998.

\bibitem{SV16}
L.~Silberman and A.~Venkatesh,
Entropy bounds and quantum unique ergodicity for Hecke eigenfunctions
on division algebras,
\emph{Contemp. Math.} \textbf{739} (2019), 171--197,
\href{https://doi.org/10.1090/conm/739/14899}{\texttt{doi:10.1090/conm/739/14899}}.

\bibitem{Sou}
K.~Soundararajan,
Quantum unique ergodicity for \(\SL_2(\Z)\backslash\mathbb H\),
\emph{Ann. of Math.} (2) \textbf{172} (2010), 1529--1538.

\bibitem{Weil}
A.~Weil,
Sur certains groupes d'op\'erateurs unitaires,
\emph{Acta Math.} \textbf{111} (1964), 143--211.

\end{thebibliography}
\end{document}